\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{enumitem,microtype,fancyhdr}
\usepackage{tikz,graphicx,caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\unitary}{\mathbin{\|}}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Nm}{N}

\hypersetup{
  pdftitle={Hyperbolic Collision Invariants and Certified Odd--Even Tiers toward Markoff Unicity},
  pdfauthor={Elleard Felix Webster Heffern},
  pdfsubject={Markoff numbers and exact computational certificates},
  pdfkeywords={Markoff numbers, unicity conjecture, Diophantine equations, computer-assisted proof, continued fractions}
}

\title{\textbf{Hyperbolic Collision Invariants and Certified Odd--Even Tiers toward Markoff Unicity}}
\author{Elleard Felix Webster Heffern\\[0.25em]
\small Independent Researcher, St. Louis, Missouri, USA\\[0.15em]
\small Corresponding author: \href{mailto:soldier@alum.mit.edu}{soldier@alum.mit.edu}}
\date{30 September 2026}

\begin{document}
\maketitle

\begin{abstract}
A collision would consist of two different ordered Markoff triples with the same largest entry $M$. We derive arithmetic conditions that every such collision must satisfy. A parametrization by hyperbolic functions factors a classical determinant identity and leads to two coupled quadratic equations. If $M$ is odd, these equations require a factorization $M=FE$ with $F,E>1$ and $\gcd(F,E)=1$. Hand proofs and exact finite computations give increasingly strong bounds, ending with $F^4,E^4\ge300000M+200000$. If $M$ is even, division of the collision quantities by four gives the same inequalities for a coprime factorization of $M/2$. These bounds yield explicit sufficient conditions for a Markoff number to be unique. The finite computations cover a proved search domain and apply necessary congruence and continued-fraction conditions. Two different arguments reject the final odd candidate: one uses continued fractions, and the other bounds the integer solutions of two quadratic equations of Pell type. Separately written programs reproduce the computations. The constants measure the strength of collision inequalities; they are not ranges through which Markoff numbers were checked. We identify the classical ingredients and the quantitative additions. Factorizations with increasingly comparable factors remain unresolved, so the general unicity conjecture is not proved.
\end{abstract}



\section{Introduction}

A \emph{Markoff triple} is a positive integral solution of
\begin{equation}
 x^2+y^2+z^2=3xyz.
 \label{eq:markoff}
\end{equation}
The equation was introduced by Markoff \cite{Markoff1879}.  An integer
occurring in such a triple is a Markoff number.  The unicity conjecture posed
by Frobenius \cite{Frobenius1913} asserts that a Markoff triple is determined,
up to permutation, by its largest entry.  The conjecture remains open.  It is
known for prime powers, twice prime powers, and several other arithmetic
families; see \cite{Baragar1996,Button1998,Button2001,LangTan2007,Zhang2007,
ChenChen2013,Srinivasan2009,Aigner2013}.

Throughout, an \emph{ordered occurrence with maximum \(M\)} means a triple
\((a,b,M)\) with \(a\le b\le M\).  An \emph{ordered collision} is a pair of
distinct such occurrences with the same maximum.  We call \(M\) \emph{unique}
when it has only one ordered occurrence, equivalently when its Markoff triple
is determined up to permutation.

\paragraph{Reading guide and notation.}
The argument uses algebra, calculus, prime factorization, and congruences. A congruence \(u\equiv v\pmod n\) means that \(n\mid u-v\). Integers are \emph{coprime} when their greatest common divisor is one. A complete prime-power block of an integer is the factor \(p^e\) containing its entire power of a prime \(p\). The notation \(\ord_p(z)\) records the exponent of \(p\) in \(z\); this is also called its \(p\)-adic valuation. A \emph{quadratic residue} is a residue that is a square modulo the stated prime.

The words \emph{packet}, \emph{floor}, and \emph{tier} will have specific meanings here. A packet is one of the displayed quadratic equations together with its integer variables and divisibility conditions. A floor is a proved lower bound for a product of its coordinates. A tier is the resulting level of the collision bound. A \emph{relaxation} keeps only some necessary conditions, so it may include tuples that do not come from Markoff triples. Excluding every tuple in this larger set also excludes actual collisions. We identify explicitly which steps use a finite computer calculation.

The hyperbolic functions need no background beyond exponentials:
\(\cosh t=(e^t+e^{-t})/2\) and \(\sinh t=(e^t-e^{-t})/2\).
The notation \(\log\) means the natural logarithm. Later, a continued fraction \([c_1;c_2,\ldots,c_r]\) means \(c_1+1/(c_2+1/(\cdots+1/c_r))\). Its digits \(c_i\) are called partial quotients. Requiring the last digit to exceed one makes the finite expansion unique.

This paper studies the arithmetic forced by an ordered collision.  Let
\((a,b,M)\) and \((a',b',M)\) form an ordered collision.  For odd \(M\), the
central chain is
\[
 \begin{gathered}
 \boxed{\text{hyperbolic four-point factorization}}
 \Longrightarrow \boxed{AB=M^2C}
 \Longrightarrow \boxed{M=FE\text{ unitary}}\\
 \Longrightarrow \boxed{\text{two defect equations}}
 \Longrightarrow \boxed{\text{residual crossed-Pell coupling}}\\
 \Longrightarrow \boxed{\text{four certified odd floors}}.
 \end{gathered}
\]
The first step supplies a geometric factorization and interpretation of
Srinivasan's identity.  The direct verification of that identity and all later algebraic reductions use integers.

The following table separates each product floor from the coefficient it gives in the collision inequality.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r l l@{}}
\toprule
tier & defect floor & provenance & quartic consequence \\
\midrule
\(99\) & \(33\) & hand proof & \(F^4,E^4\ge 99M+66\) \\
\(360\) & \(120\) & exact local enumeration & \(F^4,E^4\ge 360M+240\) \\
\(201411\) & \(67137\) & companion-prime certificate
  & \(F^4,E^4\ge 201411M+134274\) \\
\(300000\) & \(100000\) & crossed-Pell/continuant certificates
  & \(F^4,E^4\ge 300000M+200000\) \\
\bottomrule
\end{tabular}
\caption{The four certified odd tiers.  The coefficient is three times the
defect-product floor.}
\label{tab:tiers-intro}
\end{table}

For even maxima, dividing the collision quantities by four gives the following parallel bounds.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r r l l@{}}
\toprule
tier & defect floor & provenance & quartic consequence \\
\midrule
\(216\) & \(72\) & hand proof & \(F^4,E^4\ge216M+144\) \\
\(3042\) & \(1014\) & companion-prime certificate
  & \(F^4,E^4\ge3042M+2028\) \\
\(300000\) & \(100000\) & continuant-root certificate
  & \(F^4,E^4\ge300000M+200000\) \\
\bottomrule
\end{tabular}
\caption{The three certified tiers for even \(M\), after normalization by
\(M_1=M/2\).}
\label{tab:even-tiers-intro}
\end{table}

In the odd table, \(120\) is sharp for the local relaxation and \(67137\) is
sharp after the companion-prime condition.  In the even table, \(72\) and
\(1014\) are sharp for their corresponding relaxations.  In both parities,
\(100000\) is a certified cutoff, with no claim of sharpness.  None of these
numbers is a range through which Markoff unicity has merely been checked.

The factorization needed for the argument keeps every complete prime-power block on one side. This is expressed by a unitary divisor.  A divisor
\(d\mid N\) is \emph{unitary}, written \(d\unitary N\), when
\(\gcd(d,N/d)=1\).  Define
\begin{equation}
 u_*(N)=\max\{d:d\unitary N,\ d\le\sqrt N\}.
 \label{eq:ustar}
\end{equation}
The set is nonempty because it contains \(1\).

\begin{theorem}[Main collision and unicity theorem]
\label{thm:main}
If an odd Markoff number \(M>1\) admits an ordered collision, then there are
coprime unitary factors \(F,E>1\), \(M=FE\), for which
\begin{equation}
 F^4,E^4\ge 300000M+200000.
 \label{eq:mainquartic}
\end{equation}
If an even Markoff number \(M>2\) admits an ordered collision, then
\(M_1=M/2\equiv1\pmod{16}\) has coprime proper unitary factors
\(F,E>1\), \(M_1=FE\), satisfying the same bound
\eqref{eq:mainquartic}.  Consequently,
\begin{align}
 u_*(M)^4&<300000M+200000 &&\Longrightarrow M\text{ is unique}
 &&(M\text{ odd}),
 \label{eq:mainunitary-odd}\\
 u_*(M/2)^4&<300000M+200000 &&\Longrightarrow M\text{ is unique}
 &&(M\text{ even}).
 \label{eq:mainunitary-even}
\end{align}
The corresponding weaker statements hold at every tier in
Tables~\ref{tab:tiers-intro} and \ref{tab:even-tiers-intro}, with their
stated proof provenance.
\end{theorem}

\begin{corollary}[Prime-power tail]
\label{cor:tail-intro}
Let \(M=kq^e\) be an odd Markoff number, where \(q\) is prime,
\(\gcd(k,q)=1\), and \(e\ge1\).  For any
\[
 \mathcal C\in\{99,360,201411,300000\},
\]
the condition
\begin{equation}
 k^3\le \mathcal C q^e
 \label{eq:tail-intro}
\end{equation}
guarantees that \(M\) is unique, provided the tier with coefficient
\(\mathcal C\) is invoked with its stated hand or computer-assisted
provenance.
\end{corollary}

The odd collision assertion of Theorem~\ref{thm:main} is proved in
Theorem~\ref{thm:300000}, and its even counterpart in
Theorem~\ref{thm:even-tiers}.  Their unicity implications are
Theorems~\ref{thm:unitarygap} and \ref{thm:even-unitarygap}.
Corollary~\ref{cor:tail-intro} follows from
Theorem~\ref{thm:compositetail} by taking a single prime-power tail.

\subsection*{Historical position and quantitative comparison}

Classical partial results are usually formulated as arithmetic-shape
criteria.  Baragar proved unicity when one of \(M,3M-2,3M+2\) is a prime,
twice a prime, or four times a prime \cite{Baragar1996}.  Button proved the
prime case and later developed a principal-ideal and continued-fraction
method \cite{Button1998,Button2001}; Lang and Tan gave an independent proof
for prime powers \cite{LangTan2007}.  On the companion side, Zhang proved
unicity when one of \(3M\pm2\) is a prime power, four times a prime power, or
eight times a prime power \cite{Zhang2007}.  Chen and Chen subsequently
treated \(3M\pm2=kp^\ell\) for \(1\le k\le10^{10}\)
\cite{ChenChen2013}.

Srinivasan gave an elementary treatment of the prime-power and
twice-prime-power cases and further criteria in terms of ambiguous classes
and the prime divisors of \(9M^2-4\) \cite{Srinivasan2009}.  More specifically, in the
present sign convention, Srinivasan's identity
\cite[Lemma~2.1]{Srinivasan2009} is exactly
\[
 (bb'-aa')(ba'-ab')=M^2(ab-a'b'),
\]
that is, \(AB=M^2C\).  Her analysis also contains the underlying coprime
allocation of complete prime-power blocks produced by a hypothetical
nonunique maximum \cite[Theorem~5.1]{Srinivasan2009}.  Thus neither the
determinant identity itself nor, in substance, the existence of a proper
unitary split is asserted here as new.

The companion-discriminant allocation formulated below likewise has a
classical genus-theoretic antecedent.  Srinivasan's ambiguous-class analysis
and Legendre-symbol criteria detect the same mutual quadratic-residue
condition between complementary factors of \(9M^2-4\)
\cite[Theorems~5.4 and 6.1]{Srinivasan2009}.  The elementary residual equation
below is used as a bridge from the present collision variables to that
condition; priority is not claimed for the unitary or residue obstruction.
The additional bounded crossed-Pell reconstruction couples this residual
allocation back to the primitive collision slope and supplies a second exact
rejection of the final odd certificate row.

For even Markoff numbers, Zhang proved the congruence
\(M\equiv2\pmod{32}\) and companion-number criteria
\cite[Theorems~1--2]{Zhang2007}.  Srinivasan's treatment of twice prime
powers already uses the determinant identity with its forced divisibility by
\(4\), and her companion lemma states that every odd prime divisor of
\(9M^2-4\) is \(1\pmod4\)
\cite[Theorem~2.2 and Lemma~4.2]{Srinivasan2009}.  The even section below
combines these antecedents with the complementary conics and an exact
coefficient-\(6\) enumeration; it does not claim priority for the congruence,
the coprime splitting in substance, or the companion-prime condition.

Geometric reformulations also predate the present work.  Tornero's fixed-\(M\)
hyperbola
\[
 H_M:\quad x^2-3Mxy+y^2+M^2=0
\]
is exactly the conic used below \cite{Tornero2008}; a recent reformulation uses
integral necklaces \cite{Fisac2025}.  The narrower role of the hyperbolic
viewpoint here is the closed-form \(Q^x\) parametrization and the explicit
four-point factorization of the three terms in Srinivasan's identity.

\paragraph{Recent related work.}
O'Sullivan gives geometric growth and approximation estimates for real Markov trees \cite[Section~3 and Proposition~8.1]{OSullivan2026}. Yasutomi proves injectivity for substitution parameters $a\ge2$, $b=a+1$, and a partial ordering result in the classical case $a=1$, $b=2$ \cite[Theorems~1.3 and 1.5(2)]{Yasutomi2026}. The full classical case is outside his injectivity theorem. Banaian extends Aigner's ordering results to generalized $k$-Markov numbers \cite[Theorem~4]{Banaian2026}; Gyoda surveys the associated arithmetic, combinatorial, and geometric descriptions \cite{Gyoda2026}. Our question is different: given a hypothetical classical collision, how large must each factor in its forced coprime split be? The quartic bounds in Theorem~\ref{thm:main} address that question. They are not a replacement for these ordering or approximation results, and the proof does not depend on them.

\subsection*{Relation to the author's prior preprint}

The author's preprint \emph{A slope--scale factorization for prime-power and twice-prime-power Markoff unicity} (ResearchGate, 18 June 2026;
\href{https://doi.org/10.13140/RG.2.2.23525.56800}{https://doi.org/10.13140/RG.2.2.23525.56800}) developed the \(Q^x\) parametrization, the \(A,B,C,D\) identities, the collision line, the slope--scale formulas, the unitary allocation, and the coupled defect equations. The present article substantially
extends and supersedes that preprint by isolating the complementary
four-point conics and, principally, by establishing the four odd defect
floors \(33,120,67137,100000\), the normalized even floors
\(72,1014,100000\), their unitary-gap consequences, the residual crossed-Pell
reconstruction, and self-contained exact-arithmetic certificates.  Claims of
contribution below concern these quantitative extensions and their
certificates, not the previously published or publicly circulated structural
machinery.

The direct coefficient-\(1\) antecedent of the present unitary-gap
inequalities is Button's unitary-factor criterion
\cite[Corollary~6]{Button2001}: an odd
Markoff number \(M\) is unique if every coprime factorization \(M=rs\),
\(r<s\), satisfies \(s>r^3\).  In the notation of \eqref{eq:ustar}, this is
equivalent to
\[
 u_*(M)^4<M,
\]
because the possible smaller factors \(r\) are precisely the unitary
divisors below \(\sqrt M\).  Theorem~\ref{thm:main} strengthens this
coefficient-\(1\) quartic gap to
\[
 u_*(M)^4<\mathcal C M+\frac{2\mathcal C}{3},
 \qquad
 \mathcal C\in\{99,360,201411,300000\}.
\]
Thus the strongest certificate raises the coefficient of \(M\) in this
particular collision obstruction from \(1\) to \(300000\), while retaining
an exact positive additive term.  For \(M=kq^e\), the corresponding cubic
comparison changes from the coefficient-\(1\) condition \(k^3<q^e\) to
\(k^3\le\mathcal C q^e\).  At fixed \(q^e\), the final tier therefore expands
the cofactor scale in this criterion by
\(300000^{1/3}=66.943\ldots\).

This is not a blanket improvement on every earlier arithmetic family.
Button also recorded, using the then-reported computation through
\(10^{140}\), the separate conclusion for \(M=kp^\ell\) with
\(1\le k<10^{35}\) \cite{Baragar1996,Button2001}; that result and the companion-number
criteria above are nonnested with the present estimate.  Within the present
collision framework, however, the progression
\[
 99\longrightarrow360\longrightarrow201411\longrightarrow300000
\]
is a strict sequence of certified lower-bound improvements.  From the hand
tier to the final tier the quartic coefficient increases by
\(300000/99=3030.30\ldots\), and the permitted \(k\)-scale in
Corollary~\ref{cor:tail-intro} increases by
\((300000/99)^{1/3}=14.470\ldots\) at fixed \(q^e\).  Against the antecedents
above, the distinctive contribution of the present article is the
quantitative strengthening: the explicit odd and normalized-even
defect-product floors, their unitary-gap consequences, and transparent dual
exact-arithmetic certificates, now including an independent residual
crossed-Pell audit of the final odd row.  The hyperbolic factorization is
retained as a geometric interpretation and derivational bridge; it is not
asserted as the first appearance of either the fixed conic or the identity
\(AB=M^2C\).

The comparison with Button is strict at the level of sufficient unitary-gap
criteria.  The Markoff number \(51641=113\cdot457\) does not satisfy
Button's condition \(u_*(M)^4<M\), whereas it satisfies the
coefficient-\(201411\) criterion proved here; see
Example~\ref{ex:51641}.  This is a genuine strengthening of that collision
obstruction, not a claim that the uniqueness of \(51641\) was unknown by all
other methods.

The odd and even collision sectors are both treated, but their certified
inequalities still leave increasingly balanced unitary allocations.  No
result below proves the full unicity conjecture.

\section[The fixed-M conic and a hyperbolic factorization]
{The fixed-\(M\) conic and a hyperbolic factorization of Srinivasan's identity}
\label{sec:hyperbola}

Fix \(M>2\), and put
\begin{equation}
 q=\frac{3M}{2},\qquad R=\sqrt{q^2-1},\qquad Q=q+R.
 \label{eq:qRQ}
\end{equation}
Thus \(Q^{-1}=q-R\), and if \(\theta=\log Q\), then
\(q=\cosh\theta\), \(R=\sinh\theta\).  Define
\begin{equation}
 f(x)=\frac{M}{2R}(Q^x+Q^{-x}),\qquad
 g(x)=\frac{M}{2R}(Q^x-Q^{-x}).
 \label{eq:fg}
\end{equation}
Equivalently,
\[
 f(x)=\frac{M}{R}\cosh(x\theta),\qquad
 g(x)=\frac{M}{R}\sinh(x\theta).
\]

The curve parametrized below is precisely Tornero's fixed-\(M\) hyperbola
\(H_M:X^2-3MXY+Y^2+M^2=0\) \cite[p.~596]{Tornero2008}.  Tornero studies its
integral points using the recurrence \(B_{j+2}=3MB_{j+1}-B_j\), whose
characteristic roots are \(Q\) and \(Q^{-1}\).  Here we use the corresponding
continuous \(Q^x\) parametrization to place the two occurrences of an ordered
collision on one real component and factor their four-point determinants.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{Fig1_fg_log.pdf}
\caption{The functions \(f\) and \(g\) for the Markoff maximum \(M=194\), which occurs in \((5,13,194)\). The horizontal axis is linear and the vertical axis is logarithmic. The shaded interval \(0<x<1/2\) contains the parameter of the smaller entry of an ordered occurrence. The two marked points belong to this one known occurrence: \(f(c)=5\) and \(f(1-c)=13\). They do not represent a collision. The solid and dashed curves become close because \(f(x)-g(x)=(M/R)Q^{-x}\), while both approach \((M/(2R))Q^x\); hence their common large-\(x\) trend appears straight on these axes. A logarithmic axis displays only positive values. Thus \(g(0)=0\) and the negative values \(g(x)<0\) for \(x<0\) are omitted, and the dashed curve continues below the plotted range as \(x\to0^+\). The finite graph window stops at \(x=1\); the functions themselves are defined on all real \(x\).}
\label{fig:fglog}
\end{figure}

\begin{lemma}[Fixed-\(M\) parametrization]
\label{lem:fixedM}
For every real \(x\),
\begin{equation}
 f(x)^2+f(1-x)^2-3Mf(x)f(1-x)+M^2=0.
 \label{eq:fixedconic}
\end{equation}
The map \(x\in\mathbb R\mapsto(f(x),f(1-x))\) parametrizes the entire branch with both coordinates positive, once each.  The ordering \(f(x)\le f(1-x)\) holds precisely for
\(x\le1/2\).  If \((f(x),f(1-x),M)\) is an ordered Markoff triple with
maximal entry \(M>2\), then \(0<x<1/2\).  On this interval the first
coordinate increases and the second decreases.
\end{lemma}

\begin{proof}
Write \(u=x\theta\). The addition formula gives
\[
 f(1-x)=\frac M R\cosh(\theta-u)
        =qf(x)-M\sinh u.
\]
Consequently,
\[
 (f(1-x)-qf(x))^2=R^2f(x)^2-M^2.
\]
Expanding and using \(q^2-R^2=1\) proves \eqref{eq:fixedconic}.

To show that no positive point is missed, let \((X,Y)\) satisfy the conic with \(X,Y>0\). Completing the square gives
\[
 (qX-Y)^2=R^2X^2-M^2.
\]
Define \(u=\operatorname{arsinh}((qX-Y)/M)\), where \(\operatorname{arsinh}\) is the inverse of \(\sinh\). Then \(\cosh u=RX/M\), since both sides are positive. Setting \(x=u/\theta\) gives \(X=f(x)\) and \(Y=qX-M\sinh u=f(1-x)\). This also proves that the parameter is unique.

The function \(\cosh t\) is even and increases with \(|t|\). Thus \(f(x)\le f(1-x)\) is equivalent to \(|x|\le|1-x|\), or \(x\le1/2\). If \(x\le0\), then
\[
 f(1-x)\ge f(1)=\frac{3M^2}{2R}>M,
\]
because \(R<3M/2\). Such a point cannot have maximum \(M\). If \(x=1/2\), the two smaller integer entries agree. Pairwise coprimality, proved independently in Lemma~\ref{lem:prime-support}, makes both equal to \(1\). The equation then gives \(M=1\) or \(M=2\). Hence \(M>2\) requires \(0<x<1/2\).

Finally, \(f'(x)=M\theta\sinh(x\theta)/R>0\) on this interval, while \(\frac{d}{dx}f(1-x)=-M\theta\sinh((1-x)\theta)/R<0\). These signs prove the monotonicity assertions.
\end{proof}

Let \((a,b,M)\) and \((a',b',M)\) form an ordered collision.  After
interchanging the two ordered occurrences if necessary, there are
\begin{equation}
 0<c<d<\frac12
 \label{eq:cd}
\end{equation}
such that
\begin{equation}
 a=f(c),\quad a'=f(d),\quad b'=f(1-d),\quad b=f(1-c),
 \label{eq:fourpoints}
\end{equation}
and hence
\begin{equation}
 0<a<a'<b'<b<M.
 \label{eq:collisionorder}
\end{equation}

Define the three bilinear collision quantities
\begin{equation}
 A=bb'-aa',\qquad B=ba'-ab',\qquad C=ab-a'b'.
 \label{eq:ABC}
\end{equation}
The next formulas explain why these three quantities are useful. Put
\begin{equation}
 \xi=d-c,\qquad \eta=1-c-d.
 \label{eq:xieta}
\end{equation}

In the present sign convention, the identity \eqref{eq:ABM2C} below is
precisely Srinivasan's Lemma~2.1 \cite{Srinivasan2009}.  The following
proposition supplies the additional four-point geometric factorization of
its three factors.

\begin{proposition}[Hyperbolic four-point factorization]
\label{prop:hyperbolicAB}
The four-point determinants factor as
\begin{equation}
 A=Mg(\eta),\qquad B=Mg(\xi),\qquad C=g(\eta)g(\xi).
 \label{eq:hyperbolicABC}
\end{equation}
In particular,
\begin{equation}
 \boxed{AB=M^2C}.
 \label{eq:ABM2C}
\end{equation}
\end{proposition}

\begin{proof}
The identity \(\cosh u\cosh v=(\cosh(u+v)+\cosh(u-v))/2\) lets us subtract the products in pairs. It gives
\[
 \cosh((1-c)\theta)\cosh((1-d)\theta)
 -\cosh(c\theta)\cosh(d\theta)=R\sinh(\eta\theta),
\]
and
\[
 \cosh((1-c)\theta)\cosh(d\theta)
 -\cosh(c\theta)\cosh((1-d)\theta)=R\sinh(\xi\theta).
\]
Each product of two \(f\)-values has the common factor \(M^2/R^2\). Multiplying these identities by that factor gives \(A=Mg(\eta)\) and \(B=Mg(\xi)\).

For the third difference, the same product-to-sum identity gives
\[
 \cosh(c\theta)\cosh((1-c)\theta)
 -\cosh(d\theta)\cosh((1-d)\theta)
 =\sinh(\eta\theta)\sinh(\xi\theta).
\]
After multiplication by \(M^2/R^2\), this is \(C=g(\eta)g(\xi)\). The first two formulas now multiply to \(AB=M^2C\).
\end{proof}

Thus Proposition~\ref{prop:hyperbolicAB} gives a hyperbolic factorization of
a known arithmetic identity.  This factorization was the author's original
route to recognizing Srinivasan's identity in the present notation.  For
later arithmetic use, we also record a direct integral verification.

\begin{proposition}[Self-contained integral verification]
\label{prop:integralAB}
If both \((a,b,M)\) and \((a',b',M)\) satisfy the Markoff equation, then
\begin{equation}
 M^2C=AB.
 \end{equation}
If
\begin{equation}
 D=b^2-b'^2+a^2-a'^2,
 \label{eq:D}
\end{equation}
then also
\begin{equation}
 D=3MC,\qquad 9ABC=D^2.
 \label{eq:Didentities}
\end{equation}
\end{proposition}

\begin{proof}
Expand the product and collect the terms containing \(a'b'\) and \(ab\):
\begin{align*}
 AB&=(bb'-aa')(ba'-ab')\\
   &=a'b'(a^2+b^2)-ab(a'^2+b'^2).
\end{align*}
The two Markoff equations give
\[
 a^2+b^2=3Mab-M^2,\qquad a'^2+b'^2=3Ma'b'-M^2.
\]
On substitution, the two terms containing \(3Maba'b'\) cancel. What remains is \(AB=M^2(ab-a'b')=M^2C\).

Next subtract the two Markoff equations. The terms \(M^2\) cancel, leaving \(D=3MC\). Squaring gives \(D^2=9M^2C^2\). Replace one factor \(M^2C\) by \(AB\) to obtain \(D^2=9ABC\).
\end{proof}

The order \eqref{eq:collisionorder} gives \(A,B,C,D>0\).  In particular,
\(B=br+as>0\) after the displacement notation introduced below, and the
other signs follow from the identities. The strict inequality \(b<M\) follows from pairwise coprimality: \(b=M>2\) would give a common divisor.

\section{Collision line, slope-scale factorization, and unitary allocation}
\label{sec:unitary}

The slope--scale formulas and unitary allocation in this section were
previously circulated in the author's earlier slope--scale preprint (\href{https://doi.org/10.13140/RG.2.2.23525.56800}{https://doi.org/10.13140/RG.2.2.23525.56800}); they are reproduced
here to make the quantitative argument self-contained.

Put
\begin{equation}
 r=a'-a>0,\qquad s=b-b'>0.
 \label{eq:rs}
\end{equation}
Then
\begin{equation}
 C=as-br+rs,\qquad
 D=2bs-s^2-2ar-r^2.
 \label{eq:CD-rs}
\end{equation}
Combining these with \(D=3MC\) gives the collision line
\begin{equation}
 (3Ms+2r)a-(3Mr+2s)b+(3Mrs+r^2+s^2)=0.
 \label{eq:collisionline}
\end{equation}

Set
\begin{equation}
 P=3Mr+2s,\qquad S=3Ms+2r,\qquad
 d_0=\gcd(P,S),\qquad K=r^2+s^2+3Mrs.
 \label{eq:PSK}
\end{equation}
Equation \eqref{eq:collisionline} is equivalent to
\[
 S(2a+r)=P(2b-s).
\]
Because \(P/d_0\) and \(S/d_0\) are coprime, a positive integer \(j\)
satisfies
\begin{equation}
 2a+r=\frac{jP}{d_0},\qquad
 2b-s=\frac{jS}{d_0}.
 \label{eq:jparam}
\end{equation}

\begin{proposition}[Slope and scale identities]
\label{prop:slopescale}
Every ordered collision satisfies
\begin{align}
 C&=\frac{j(s^2-r^2)}{d_0},&
 B&=\frac{jK}{d_0},
 \label{eq:BCparam}\\
 A&=\frac{M^2(s^2-r^2)}{K},
 \label{eq:slopeA}\\
 B^2&=\frac{K(K+4M^2)}{9M^2-4}.
 \label{eq:scaleB}
\end{align}
\end{proposition}

\begin{proof}
Solve \eqref{eq:jparam} explicitly:
\[
 a=\frac12\left(\frac{jP}{d_0}-r\right),\qquad
 b=\frac12\left(\frac{jS}{d_0}+s\right).
\]
Use \(a'=a+r\), \(b'=b-s\), and the definitions of \(B,C\). Substitution gives
\[
 C=as-br+rs=\frac{j(sP-rS)}{2d_0}
   =\frac{j(s^2-r^2)}{d_0},
\]
\[
 B=br+as=\frac{j(rS+sP)}{2d_0}=\frac{jK}{d_0}.
\]
Since \(C,j,d_0>0\), we have \(s^2-r^2>0\). Dividing \(M^2C=AB\) by the positive \(B\) proves \eqref{eq:slopeA}.

The same substitution into \(A=b(b-s)-a(a+r)\) yields
\[
 A=\frac{(s^2-r^2)((9M^2-4)j^2-d_0^2)}{4d_0^2}.
\]
Equate this expression to \eqref{eq:slopeA} and cancel \(s^2-r^2>0\). The result is
\[
 ((9M^2-4)j^2-d_0^2)K=4M^2d_0^2.
\]
Rearranging and multiplying by \(K/d_0^2\), then using \(B=jK/d_0\), gives \eqref{eq:scaleB}.
\end{proof}

We now reduce the slope.  Write
\[
 r=Gr_0,\qquad s=Gs_0,\qquad \gcd(r_0,s_0)=1,
\]
and define
\begin{equation}
 T_0=s_0^2-r_0^2,\qquad
 K_0=r_0^2+s_0^2+3Mr_0s_0.
\end{equation}
Equation \eqref{eq:BCparam} shows that \(T_0>0\), and all quotients below are
positive.
Let
\begin{equation}
 \Gamma=\gcd(K_0,T_0),\qquad
 K_0=L\Gamma,\qquad T_0=W\Gamma,
 \qquad \gcd(L,W)=1.
 \label{eq:LGammaW}
\end{equation}
Formula \eqref{eq:slopeA} becomes
\begin{equation}
 A=\frac{M^2W}{L}.
 \label{eq:AL}
\end{equation}
Thus \(L\mid M^2\).  Write
\begin{equation}
 M^2=LN,\qquad A=NW.
 \label{eq:LN}
\end{equation}

\begin{lemma}[Scale divisor]
\label{lem:scale-divisor}
If \(M\) is odd, then \(L\mid B\).
\end{lemma}

\begin{proof}
It is enough to compare the exponent of each prime in \(L\) and \(B\). Let \(p\mid L\). Because \(L\mid M^2\) and \(M\) is odd, \(p\) is an odd divisor of \(M\). Thus \(9M^2-4\equiv-4\not\equiv0\pmod p\).

We have
\[
 K=G^2L\Gamma,\qquad K+4M^2=L(G^2\Gamma+4N).
\]
Both factors on the right of \((9M^2-4)B^2=K(K+4M^2)\) are divisible by \(L\). Write \(\ord_p(z)\) for the exponent of \(p\) in a positive integer \(z\). Comparing exponents gives
\[
 2\ord_p(B)=\ord_p(K)+\ord_p(K+4M^2)\ge2\ord_p(L).
\]
Thus every prime occurs in \(B\) to at least its exponent in \(L\), which proves \(L\mid B\).
\end{proof}

We use two elementary facts about Markoff entries.

\begin{lemma}[Coprimality and prime support]
\label{lem:prime-support}
The entries of a Markoff triple are pairwise coprime.  Every odd prime
dividing a Markoff number is \(1\pmod4\).  In particular, \(3\) divides no
Markoff number.
\end{lemma}

\begin{proof}
We first prove coprimality by descent. If a prime divides two entries of a Markoff triple, the equation forces it to divide the third. Order the entries as \(x\le y\le z\). Regarding the equation as a quadratic in its last entry gives the other integer root
\[
 z'=3xy-z=\frac{x^2+y^2}{z}>0.
\]
For \(P(u)=u^2-3xyu+x^2+y^2\),
\[
 P(y)=x^2-y^2(3x-2)<0
\]
unless \(x=y=1\). Since the leading coefficient is positive, \(P(y)<0\) places \(y\) strictly between its two roots. The root \(z\) is at least \(y\), so the other root satisfies \(0<z'<y\).

Replacing \(z\) by \(z'\), and reordering, strictly decreases the maximum until \(x=y=1\). At that point the equation gives \(z=1\) or \(2\); the triple \((1,1,2)\) also moves to \((1,1,1)\). A prime dividing all three entries would remain a common divisor under every move, but it cannot divide the final triple. No such prime exists, proving pairwise coprimality.

Now let an odd prime \(p\) divide an entry \(M\) of \((a,b,M)\). Coprimality allows division by \(a\) modulo \(p\), giving
\[
 1+(ba^{-1})^2\equiv0\pmod p.
\]
Thus \(-1\) is a square modulo \(p\). A square root of \(-1\) has multiplicative order four, so four divides the order \(p-1\) of the nonzero residue group. Hence \(p\equiv1\pmod4\), which excludes \(p=3\).
\end{proof}

\begin{lemma}[No split prime]
\label{lem:no-split}
If an odd prime \(p\mid M\) divides both \(A\) and \(B\), then the ordered
collision is impossible.
\end{lemma}

\begin{proof}
By pairwise coprimality, none of \(a,b,a',b'\) is divisible by \(p\), so all four have inverses modulo \(p\). Put \(t=ba^{-1}\) and \(t'=b'(a')^{-1}\). Dividing \(B\equiv0\) by \(aa'\) gives \(t=t'\); dividing \(A\equiv0\) by \(aa'\) gives \(tt'=1\). Together these imply \(t^2=1\).

The Markoff equation, divided by \(a^2\) modulo \(p\), instead gives \(t^2=-1\). This would imply \(2\equiv0\pmod p\), impossible for an odd prime.
\end{proof}

\begin{theorem}[Odd unitary collision allocation]
\label{thm:allocation}
If an odd Markoff number \(M\) admits an ordered collision, then there are
coprime integers \(F,E>1\) and positive integers \(H,W\) such that
\begin{equation}
 M=FE,\qquad A=F^2W,\qquad B=E^2H,\qquad C=HW.
 \label{eq:unitarypacket}
\end{equation}
Each of \(F,E\) is a unitary divisor of \(M\).
\end{theorem}

\begin{proof}
Consider a complete prime-power factor \(p^e\) of \(M\). Its square \(p^{2e}\) occurs in \(M^2=LN\). If a positive power of \(p\) occurred in both \(L\) and \(N\), then \(A=NW\) and \(L\mid B\) would give \(p\mid A,B\). Lemma~\ref{lem:no-split} excludes this. Thus the entire power \(p^{2e}\) belongs to one of \(L,N\).

Doing this for every prime gives
\[
 L=E^2,\qquad N=F^2,\qquad M=FE,\qquad\gcd(F,E)=1.
\]
Both factors exceed one. If \(L=1\), then \(A=M^2W\), contradicting \(0<A<bb'<M^2\). If \(N=1\), then \(M^2=L\mid B\), contradicting \(0<B<ba'<M^2\).

Now \(A=NW=F^2W\). Also \(E^2=L\mid B\), so \(B=E^2H\) for an integer \(H>0\). Substitute these expressions in \(M^2C=AB\) and cancel \(M^2=F^2E^2\) to obtain \(C=HW\). The coprimality of \(F,E\) is exactly the assertion that they are complementary unitary divisors.
\end{proof}

\begin{remark}
Proper coprime factorizations of a hypothetical nonunique maximum underlie
Srinivasan's Theorem~5.1 and Button's Corollary~6
\cite{Srinivasan2009,Button2001}.  Theorem~\ref{thm:allocation} records the
exact allocation to \(A,B,C\) in the notation required for the defect packets.
\end{remark}

\section{Complementary hyperbolic factors and the defect packets}
\label{sec:defects}

The coupled defect equations below were also circulated in
the author's earlier slope--scale preprint (\href{https://doi.org/10.13140/RG.2.2.23525.56800}{https://doi.org/10.13140/RG.2.2.23525.56800}); they are reproved here from the complementary
four-point conics in the form required by the certified tiers.

The same four hyperbolic points used to factor \(AB=M^2C\) produce the
two equations on which all four odd tiers rest.  Define
\begin{equation}
 \widehat A=3Maa'-a'b-ab',\qquad
 \widehat B=3Mab'-aa'-bb'.
 \label{eq:AhatBhat}
\end{equation}
Along with \(\xi,\eta\) from \eqref{eq:xieta}, put
\begin{equation}
 \tau=c+d,\qquad \upsilon=1-d+c.
\end{equation}
Then \(0<\tau,\upsilon<1\), \(\eta+\tau=1\), and
\(\xi+\upsilon=1\).

\begin{lemma}[Complementary four-point conics]
\label{lem:fourpoint}
One has
\begin{equation}
 \widehat A=Mg(\tau),\qquad \widehat B=Mg(\upsilon),
 \label{eq:hatg}
\end{equation}
and, for \(0<x<1\),
\begin{equation}
 g(x)^2+g(1-x)^2+3Mg(x)g(1-x)=M^2.
 \label{eq:gconic}
\end{equation}
Consequently,
\begin{align}
 A^2+\widehat A^2+3MA\widehat A&=M^4,
 \label{eq:Aconic}\\
 B^2+\widehat B^2+3MB\widehat B&=M^4.
 \label{eq:Bconic}
\end{align}
\end{lemma}

\begin{proof}
We make the two product calculations explicit. Using \(2q=3M\) and \(\cosh(\theta-u)=q\cosh u-R\sinh u\), we obtain
\begin{align*}
 &2q\cosh(c\theta)\cosh(d\theta)
 -\cosh(d\theta)\cosh((1-c)\theta)\\
 &\hspace{25mm}-\cosh(c\theta)\cosh((1-d)\theta)
 =R\sinh((c+d)\theta).
\end{align*}
The corresponding identity for the other factor is
\begin{align*}
 &2q\cosh(c\theta)\cosh((1-d)\theta)
 -\cosh(c\theta)\cosh(d\theta)\\
 &\hspace{25mm}-\cosh((1-c)\theta)\cosh((1-d)\theta)
 =R\sinh((1-d+c)\theta).
\end{align*}
Multiplication by \(M^2/R^2\) proves \(\widehat A=Mg(\tau)\) and \(\widehat B=Mg(\upsilon)\). Both are positive because \(\tau,\upsilon>0\).

For the conic, the addition formula for \(\sinh(u+v)\) gives
\[
 \sinh^2u+\sinh^2v+2\cosh(u+v)\sinh u\sinh v
 =\sinh^2(u+v).
\]
Take \(u=x\theta\), \(v=(1-x)\theta\), so \(u+v=\theta\). Multiply by \(M^2/R^2\) and use \(\sinh\theta=R\), \(2\cosh\theta=3M\). This proves \eqref{eq:gconic}. The pairs \((\eta,\tau)\) and \((\xi,\upsilon)\) each sum to one. Substituting them and multiplying by \(M^2\) proves \eqref{eq:Aconic} and \eqref{eq:Bconic}.
\end{proof}

\begin{theorem}[Coupled defect packets]
\label{thm:defect-packets}
For every hypothetical odd collision there are positive integers \(n,m\)
such that
\begin{align}
 n^2+3MHn+H^2&=F^4,
 \label{eq:defectF}\\
 m^2+3MWm+W^2&=E^4.
 \label{eq:defectE}
\end{align}
Moreover,
\begin{equation}
 \gcd(F,H)=\gcd(H,n)=1,\qquad
 \gcd(E,W)=\gcd(W,m)=1.
 \label{eq:defectgcds}
\end{equation}
\end{theorem}

\begin{proof}
First we show that the complementary factors have the required square divisors. Let \(p^e\unitary F\), and suppose \(v=\ord_p(\widehat A)<2e\). In \eqref{eq:Aconic}, the term \(\widehat A^2\) has exponent \(2v\). The exponents of \(A^2\) and \(M^4\) are at least \(4e>2v\), and that of \(3MA\widehat A\) is at least \(3e+v>2v\).

This is impossible: dividing the equation by \(p^{2v}\) and reducing modulo \(p\) would leave exactly one nonzero term. Hence \(\ord_p(\widehat A)\ge2e\). For every prime of \(F\), this proves \(F^2\mid\widehat A\). The identical argument with \(E,B,\widehat B\) proves \(E^2\mid\widehat B\). Write
\[
 \widehat A=F^2m,\qquad\widehat B=E^2n.
\]
Substitute these and \eqref{eq:unitarypacket} into the two conics. Dividing the first by \(F^4\) gives \eqref{eq:defectE}; dividing the second by \(E^4\) gives \eqref{eq:defectF}. The integers \(m,n\) are positive because the complementary factors are positive.

If a prime divided both \(F\) and \(H\), it would divide both \(A=F^2W\) and \(B=E^2H\), contrary to Lemma~\ref{lem:no-split}. Thus \(\gcd(F,H)=1\); the same reasoning gives \(\gcd(E,W)=1\). A prime dividing \(H,n\) would, by \eqref{eq:defectF}, also divide \(F^4\), hence \(F\), which is impossible. This proves \(\gcd(H,n)=1\). Applying the same argument to the other equation proves \(\gcd(W,m)=1\).
\end{proof}

The quadratic equations also have a useful interpretation through conjugate numbers.  In the ring of numbers of the form \(u+vQ_M\), with \(u,v\in\Z\), namely the real quadratic order
\[
 \mathcal O_M=\Z\left[\frac{3M+\sqrt{9M^2-4}}2\right],
\]
one has
\[
 \Nm(x+yQ_M)=x^2+3Mxy+y^2,\qquad
 Q_M=\frac{3M+\sqrt{9M^2-4}}2.
\]
Thus \eqref{eq:defectF}--\eqref{eq:defectE} are norm equations of fourth
powers.  Here the norm is the product obtained by replacing the square root by each of its two signs. This interpretation provides context; the bounds below use only the displayed integer equations.

\section[The hand tier: 33 and 99]{The hand tier: \(33\) and \(99\)}
\label{sec:hand}

Abstract one defect equation as
\begin{equation}
 x^2+y^2+3TOxy=T^4.
 \label{eq:genericdefect}
\end{equation}
For a collision packet, either
\[
 (T,O,x,y)=(F,E,H,n)
 \quad\text{or}\quad
 (T,O,x,y)=(E,F,W,m).
\]
By Theorem~\ref{thm:allocation}, Lemma~\ref{lem:prime-support}, and
\eqref{eq:defectgcds}, the local block conditions are
\begin{equation}
 T,O>1,\quad \gcd(T,O)=1,\quad 2\nmid TO,\quad 3\nmid TO,
 \quad p\mid TO\Longrightarrow p\equiv1\pmod4,
 \quad \gcd(x,y)=1.
 \label{eq:blockconditions}
\end{equation}

\begin{lemma}[The \(33\)-lemma]
\label{lem:33}
Every solution of \eqref{eq:genericdefect} satisfying
\eqref{eq:blockconditions} has
\begin{equation}
 xy\ge33.
\end{equation}
\end{lemma}

\begin{proof}
Reduce \eqref{eq:genericdefect} modulo \(3\). Since \(3\nmid T\), it gives \(x^2+y^2\equiv1\pmod3\). The only square residues are zero and one, so exactly one of \(x,y\) is divisible by \(3\). In particular, \(3\mid xy\). Reduction modulo \(T\) also gives \(T\mid x^2+y^2\).

Suppose \(xy<33\), and use symmetry to take \(x\le y\). Listing the coprime factor pairs of the positive multiples of three below \(33\) gives
\[
\begin{gathered}
(1,3),(1,6),(1,9),(1,12),(1,15),(1,18),(1,21),(1,24),(1,27),(1,30),\\
(2,3),(2,9),(2,15),(3,4),(3,5),(3,7),(3,8),(3,10),(5,6).
\end{gathered}
\]
Because \(T\) is odd, \(T^4\equiv1\pmod{16}\). Every integer whose prime divisors are \(1\pmod4\) is itself \(1\pmod4\), so \(TO\) must have residue \(1,5,9\), or \(13\) modulo \(16\). For each listed pair, test these four residues in the equation, and then list the divisors \(T>1\) of \(x^2+y^2\) having the required prime divisors. The surviving six choices are
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\{x,y\}&x^2+y^2&T\\\hline
\{1,9\}&82&41\\
\{1,21\}&442&13,17,221\\
\{3,7\}&58&29\\
\{3,8\}&73&73.
\end{array}
\]
For each choice, the equation determines \(O\):
\begin{equation}
 O=\frac{T^3-(x^2+y^2)/T}{3xy}.
 \label{eq:solveO}
\end{equation}
In the same order, these values are
\[
 \frac{68919}{27},\quad\frac{2163}{63},\quad
 \frac{4887}{63},\quad\frac{10793859}{63},\quad
 \frac{24387}{63},\quad5403.
\]
The first five are not integers. The last is divisible by three, which the block conditions exclude. Thus every possible pair below \(33\) is rejected.
\end{proof}

\begin{theorem}[Hand quartic tier]
\label{thm:99}
Every hypothetical odd collision satisfies
\begin{equation}
 Hn,Wm\ge33,\qquad
 F^4,E^4\ge99M+66.
 \label{eq:99tier}
\end{equation}
It also satisfies the strict cubic imbalance
\begin{equation}
 E<\frac{F^3}{99},\qquad F<\frac{E^3}{99}.
 \label{eq:99imbalance}
\end{equation}
\end{theorem}

\begin{proof}
Each of the two collision packets satisfies the hypotheses of Lemma~\ref{lem:33}. Therefore \(Hn\ge33\) and \(Wm\ge33\). The inequality \((x-y)^2\ge0\) gives \(x^2+y^2\ge2xy\), so either packet yields
\[
 T^4=x^2+y^2+3Mxy\ge(3M+2)xy\ge33(3M+2).
\]
This proves both quartic inequalities. For the first cubic inequality, use the strictly positive square terms to get
\[
 F^4>3MHn\ge99M=99FE.
\]
Divide by \(99F>0\) to obtain \(E<F^3/99\). Exchanging the two packets gives \(F<E^3/99\).
\end{proof}

\section{The exact finite certificate and the other three tiers}
\label{sec:certificate}

The finite reduction follows directly from \eqref{eq:solveO}.  Fix a positive integer upper
product bound \(B\).  By symmetry take \(x\le y\).  There are finitely many
pairs \(xy<B\); for each pair, \(T\) must be a divisor of \(x^2+y^2\), and
then \(O\) is forced by \eqref{eq:solveO}.  More explicitly, \(1\le x\le\lfloor\sqrt{B-1}\rfloor\) and \(x\le y\le\lfloor(B-1)/x\rfloor\). Listing those pairs, all divisors \(T\), and each forced \(O\) covers the entire range. Thus no bound on \(T\) or \(O\) is guessed.

The primary certificate executes the following exact loop.
\begin{lstlisting}[language=Python,caption={Core finite reduction (schematic).}]
for x <= y with lower <= x*y < upper:
    reject unless exactly one of x,y is divisible by 3
    for T in divisors(x*x + y*y):
        reject unless T is an admissible block
        O = (T**3 - (x*x+y*y)//T) / (3*x*y)
        retain only integral O>1 with gcd(T,O)=1
        retain only admissible O
\end{lstlisting}
The submitted source uses explicit failure checks rather than Python
\texttt{assert}, so optimization flags cannot disable verification.  It
deliberately searches the larger domain in which \(\gcd(x,y)=1\) is not
imposed; eliminating every point in this superset proves the required claim.
A second program, written separately and runnable on its own, orders the search by the product \(N=xy\), enumerates the factor pairs of \(N\), and reimplements every
arithmetic routine without importing the primary program.  The primary
program's \texttt{--mode both} option is an internal product-order cross-check
that reuses its arithmetic helpers; it is not the standalone verifier.

\subsection[The local floor 120 and coefficient 360]
{The local floor \(120\) and coefficient \(360\)}

The exact search over \(33\le xy<120\) leaves no admissible row.  Before the
final prime-support test on \(O\), the sole row is
\[
 (x,y,T,O)=(1,33,109,13081),\qquad 13081=103\cdot127,
\]
and both prime factors are \(3\pmod4\).  At the boundary,
\begin{equation}
 (x,y,T,O)=(5,24,601,603005),\qquad xy=120,
 \label{eq:localboundary}
\end{equation}
satisfies the equation and all local block conditions.  Hence \(120\) is
sharp for this relaxation.

\begin{proposition}[Local exact tier]
\label{prop:360}
Every hypothetical odd collision satisfies
\begin{equation}
 Hn,Wm\ge120,\qquad
 F^4,E^4\ge360M+240.
 \label{eq:360tier}
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:33} already excludes \(xy<33\). The finite search described above covers every pair with \(33\le xy<120\), every possible divisor \(T\), and the resulting forced value of \(O\). It leaves no admissible row, even though its search domain is larger than the collision domain. Thus each collision packet must have \(xy\ge120\).

Apply this conclusion to \((x,y)=(H,n)\) and \((W,m)\). In each equation, \(x^2+y^2\ge2xy\) then gives
\[
 T^4\ge(3M+2)xy\ge120(3M+2)=360M+240.
\]
This is a computer-assisted step: the proved finite reduction and its exact exhaustive certificate together establish the product floor.
\end{proof}

\subsection[The companion-prime filter and coefficient 201411]
{The companion-prime filter and coefficient \(201411\)}

The next filter is an automatic property of a genuine Markoff entry.

\begin{lemma}[Companion-prime necessity]
\label{lem:companion}
If \(M\) is a Markoff number, every odd prime divisor of
\((3M-2)(3M+2)=9M^2-4\) is \(1\pmod4\).
\end{lemma}

\begin{proof}
Rearranging the Markoff equation gives two sum-of-squares identities:
\begin{equation}
 (b-a)^2+M^2=ab(3M-2),\qquad
 (a+b)^2+M^2=ab(3M+2).
 \label{eq:companionidentities}
\end{equation}
Let an odd prime \(p\) divide either companion \(3M-2\) or \(3M+2\). It cannot divide \(M\), since that would also force \(p\mid2\). Reduce the corresponding identity modulo \(p\) and divide by \(M^2\). It shows that \(-1\) is a square modulo \(p\). As in Lemma~\ref{lem:prime-support}, this forces \(p\equiv1\pmod4\).
\end{proof}

The intentionally enlarged enumeration for \(120\le xy<100000\) has nineteen
rows, listed in Table~\ref{tab:survivors}.  Eighteen satisfy
\(\gcd(x,y)=1\); the row with \(xy=75000\) has \(\gcd(x,y)=25\) and is retained
to make the superset search explicit.  Of all nineteen rows, eighteen contain
a displayed prime \(\ell\equiv3\pmod4\) dividing a companion \(3TO-2\) or
\(3TO+2\).
The sole companion-admissible row is
\begin{equation}
 (x,y,T,O)=(23,2919,1145,7453),\qquad xy=67137.
 \label{eq:exceptionalrow}
\end{equation}
It proves sharpness at \(67137\) for the local-plus-companion relaxation.

\begin{proposition}[Companion exact tier]
\label{prop:201411}
Every hypothetical odd collision satisfies
\begin{equation}
 Hn,Wm\ge67137,\qquad
 F^4,E^4\ge201411M+134274.
 \label{eq:201411tier}
\end{equation}
\end{proposition}

\begin{proof}
For each packet, the product \(TO\) is the actual common maximum \(M\). Lemma~\ref{lem:companion} therefore supplies a necessary condition on both of its companions. The local tier already excludes products below \(120\). In the complete table for \(120\le xy<100000\), every row with \(xy<67137\) fails that necessary companion condition.

Hence both packets satisfy \(xy\ge67137\). Using \(x^2+y^2\ge2xy\) once more gives
\[
 T^4\ge(3M+2)xy\ge67137(3M+2)=201411M+134274.
\]
The conclusion uses the exact finite enumeration; no assumption that an arbitrary surviving row is a Markoff collision is made.
\end{proof}

\subsection[Residual companion allocation and a crossed Pell-type equation]
{Residual companion allocation and a crossed Pell-type equation}
\label{sec:residual-companion}

The slope and scale formulas also divide the companion discriminant \(\Delta_M\) into coprime factors. The word discriminant here refers to the square-root expression arising from the quadratic equation; we will use its explicit value.  Put
\[
 \Delta_M=9M^2-4,\qquad
 P_0=3Mr_0+2s_0,\qquad S_0=3Ms_0+2r_0.
\]

\begin{proposition}[Residual companion allocation]
\label{prop:residual-companion}
For every hypothetical odd collision,
\begin{equation}
 d_0=G\Gamma,\qquad H=jG,
 \label{eq:d0-H-residual}
\end{equation}
and \(\Gamma\) is a unitary divisor of \(\Delta_M\).  More precisely, put
\begin{equation}
 \Gamma^\ast=\frac{\Delta_M}{\Gamma}.
 \label{eq:Gamma-star-residual}
\end{equation}
Then
\begin{equation}
 \gcd(\Gamma,\Gamma^\ast)=1,\qquad
 \Gamma^\ast j^2-\Gamma G^2=4F^2.
 \label{eq:residual-Pell}
\end{equation}
Furthermore,
\begin{equation}
 \gcd(\Gamma,M)=\gcd(\Gamma,j)=\gcd(\Gamma^\ast,G)=1.
 \label{eq:residual-coprime}
\end{equation}
If
\begin{equation}
 Z_F=2n+3MH-2F^2,
 \label{eq:ZF}
\end{equation}
then
\begin{equation}
 Z_F=G^2\Gamma,\qquad
 G^2=\gcd(Z_F,H^2).
 \label{eq:ZF-extraction}
\end{equation}
Thus the residual data \(G,j,\Gamma,\Gamma^\ast\) are determined by the
ordered packet \((F,E,H,n)\), with \(M=FE\).
\end{proposition}

\begin{proof}
We first identify the common divisor in the slope formulas. Since \(P=GP_0\) and \(S=GS_0\), write \(d_0=G\delta\), where \(\delta=\gcd(P_0,S_0)\). At least one of \(P_0,S_0\) is odd, because \(M\) is odd and the coprime integers \(r_0,s_0\) cannot both be even. Thus \(\delta\) is odd. The identities
\[
 s_0P_0-r_0S_0=2T_0,\qquad
 s_0P_0=K_0+T_0,\qquad r_0S_0=K_0-T_0
\]
show that \(\delta\mid T_0\), and then \(\delta\mid K_0\). Hence \(\delta\mid\Gamma\).

For the reverse divisibility, \(K_0\) is odd for either possible parity pattern of \(r_0,s_0\), so \(\Gamma\) is odd. Also \(\gcd(\Gamma,r_0s_0)=1\): a prime dividing \(\Gamma\) and one slope coordinate would divide the other by \(T_0=s_0^2-r_0^2\). The last two displayed identities therefore allow cancellation of \(r_0,s_0\) modulo \(\Gamma\), giving \(\Gamma\mid P_0,S_0\). Thus \(\delta=\Gamma\) and \(d_0=G\Gamma\).

Next, direct linear combinations give
\begin{equation}
 3MP_0-2S_0=\Delta_Mr_0,\qquad
 3MS_0-2P_0=\Delta_Ms_0.
 \label{eq:companion-adjugate}
\end{equation}
Both left sides are divisible by \(\Gamma\). Since \(r_0,s_0\) are coprime, an integer combination of them is one, so \(\Gamma\mid\Delta_M\). As \(M\) is odd, \(\gcd(M,\Delta_M)=\gcd(M,4)=1\). In particular, \(\gcd(\Gamma,M)=1\).

Use \(K=G^2E^2\Gamma\) and \(d_0=G\Gamma\) in the formula for \(B\):
\[
 B=\frac{jK}{d_0}=jGE^2=HE^2.
\]
Cancel \(E^2\) to obtain \(H=jG\). Substitute these same quantities into \eqref{eq:scaleB}. Cancellation gives
\[
 \Delta_Mj^2=\Gamma(G^2\Gamma+4F^2).
\]
Writing \(\Delta_M=\Gamma\Gamma^\ast\) and dividing by \(\Gamma\) proves \eqref{eq:residual-Pell}.

If a prime divided both \(\Gamma,\Gamma^\ast\), that equation would force it to divide \(4F^2\). It is odd and coprime to \(F\mid M\), a contradiction. Hence the allocation is unitary. The same reduction modulo a common prime of \(\Gamma,j\), or of \(\Gamma^\ast,G\), proves the remaining coprimalities.

Finally, complete the square in the first defect equation:
\[
 (2n+3MH)^2=4F^4+H^2\Delta_M.
\]
The right side exceeds \(4F^4\), so \(Z_F=2n+3MH-2F^2>0\), and
\[
 H^2\Delta_M=Z_F(Z_F+4F^2).
\]
The residual equation and \(H=jG\) give the same product as
\[
 (G^2\Gamma)(G^2\Gamma+4F^2).
\]
The function \(t(t+4F^2)\) increases strictly for \(t>0\). Its two positive inputs must therefore agree: \(Z_F=G^2\Gamma\). Since \(H^2=G^2j^2\) and \(\gcd(\Gamma,j)=1\), taking a greatest common divisor gives \(\gcd(Z_F,H^2)=G^2\). Thus the packet determines \(G\), then \(j=H/G\), then \(\Gamma=Z_F/G^2\), and finally \(\Gamma^\ast=\Delta_M/\Gamma\).
\end{proof}

\begin{remark}[Relation with the principal-genus obstruction]
\label{rem:principal-genus}
For every prime \(p\mid\Gamma\), equation \eqref{eq:residual-Pell} shows
that \(\Gamma^\ast\) is a quadratic residue modulo \(p\); for every
\(p\mid\Gamma^\ast\), it shows that \(-\Gamma\) is a quadratic residue
modulo \(p\).  By Lemma~\ref{lem:companion}, all these primes are
\(1\pmod4\), so the second condition may equivalently be stated with
\(\Gamma\) in place of \(-\Gamma\).  These are the quadratic-residue conditions, written using Legendre symbols, occurring in Srinivasan's principal-genus method
\cite[Theorem~5.1, Definition~3.1, and Theorems~5.4 and 6.1]{Srinivasan2009};
no priority is claimed
for this residue obstruction.  The additional ingredient below is its
simultaneous coupling to the primitive collision slope.
\end{remark}

Factor the two coprime companions according to the residual allocation:
\begin{equation}
 3M-2=\alpha\bar\alpha,\qquad
 3M+2=\beta\bar\beta,\qquad
 \Gamma=\alpha\beta,\qquad
 \Gamma^\ast=\bar\alpha\bar\beta,
 \label{eq:companion-four-blocks}
\end{equation}
The bars in this notation denote complementary integer factors, not complex conjugates. Here \(\alpha=\gcd(\Gamma,3M-2)\) and
\(\beta=\gcd(\Gamma,3M+2)\).  The allocation is unitary within each
companion.

\begin{theorem}[Crossed slope equation]
\label{thm:crossed-slope}
For every hypothetical odd collision there are positive integers
\(\lambda,\mu\) such that
\begin{align}
 r_0+s_0&=\alpha\lambda,
 &s_0-r_0&=\beta\mu,
 \label{eq:slope-companion-divisibility}\\
 W&=\lambda\mu<E^2,
 &\gcd(\lambda,\mu)&\in\{1,2\},
 \label{eq:slope-product-bound}
\end{align}
and
\begin{equation}
 \boxed{\alpha\bar\beta\lambda^2
       -\beta\bar\alpha\mu^2=4E^2.}
 \label{eq:crossed-Pell}
\end{equation}
The positive solution satisfies the following collision inequalities
\begin{equation}
 \alpha\lambda>\beta\mu,\qquad
 \bar\beta\lambda>\bar\alpha\mu.
 \label{eq:crossed-chamber}
\end{equation}
Moreover,
\begin{equation}
 1<\Gamma<\Delta_M,\qquad
 \alpha<3M-2,\qquad \beta<3M+2.
 \label{eq:proper-companion-split}
\end{equation}
\end{theorem}

\begin{proof}
Put \(u=r_0+s_0\) and \(v=s_0-r_0\); both are positive. From \(\Gamma\mid P_0,S_0\), we get
\[
 \Gamma\mid S_0+P_0=(3M+2)u,\qquad
 \Gamma\mid S_0-P_0=(3M-2)v.
\]
The odd numbers \(3M-2\) and \(3M+2\) are coprime: a common divisor would divide four. Thus \(\alpha\mid3M-2\) is coprime to \(3M+2\), and \(\beta\mid3M+2\) is coprime to \(3M-2\). Cancellation gives \(\alpha\mid u\) and \(\beta\mid v\). Write \(u=\alpha\lambda\), \(v=\beta\mu\), with \(\lambda,\mu>0\).

Since \(T_0=uv\) and \(\Gamma=\alpha\beta\),
\[
 W=T_0/\Gamma=\lambda\mu.
\]
Also \(A=F^2W<M^2=F^2E^2\), so \(W<E^2\). Coprimality of \(r_0,s_0\) implies \(\gcd(u,v)\in\{1,2\}\). Dividing \(u,v\) by the odd numbers \(\alpha,\beta\) cannot introduce a common prime and cannot remove their common factor two. Thus \(\gcd(\lambda,\mu)=\gcd(u,v)\in\{1,2\}\).

Now expand \(K_0\) in terms of \(u,v\):
\[
 4K_0=(3M+2)u^2-(3M-2)v^2,
 \qquad K_0=E^2\Gamma.
\]
Substitute the four companion factors and \(u=\alpha\lambda\), \(v=\beta\mu\), then divide by \(\Gamma=\alpha\beta\). This proves \eqref{eq:crossed-Pell}. The first inequality in \eqref{eq:crossed-chamber} is \(u>v\). The second follows from
\[
 2P_0=(3M+2)u-(3M-2)v
      =\Gamma(\bar\beta\lambda-\bar\alpha\mu)>0.
\]

To prove that the companion split is proper, use the original ordering:
\[
 G(r_0+s_0)=r+s=(b-a)-(b'-a')<M,
 \qquad G(s_0-r_0)=s-r<M.
\]
In particular, \(G<M\). If \(\Gamma=1\), then \(\Gamma^\ast=\Delta_M\), and \eqref{eq:residual-Pell}, with \(j\ge1\), gives
\[
 \Delta_M\le G^2+4F^2<5M^2.
\]
But \(\Delta_M=9M^2-4>5M^2\) for \(M>1\), a contradiction. Thus \(\Gamma>1\). Also
\[
 \alpha\le r_0+s_0<M/G\le M<3M-2,
\]
and \(\beta\le s_0-r_0<M/G\le M<3M+2\). These prove the two proper-factor bounds. They exclude \(\Gamma=\Delta_M\) as well.
\end{proof}

The second packet also recovers the primitive slope.  This removes an
otherwise possible ambiguity about which packet realizes a row of the finite
certificate.

\begin{lemma}[Slope reconstruction from the second packet]
\label{lem:second-packet-reconstruction}
For every hypothetical odd collision,
\begin{equation}
 m=\frac{r_0P_0}{\Gamma},\qquad
 E^2+W=\frac{s_0P_0}{\Gamma}.
 \label{eq:second-packet-reconstruction}
\end{equation}
Consequently, if
\begin{equation}
 k=\gcd(m,E^2+W),
 \label{eq:k-reconstruction}
\end{equation}
then
\begin{equation}
 k=\frac{P_0}{\Gamma},\qquad
 r_0=\frac{m}{k},\qquad
 s_0=\frac{E^2+W}{k}.
 \label{eq:slope-reconstruction}
\end{equation}
Thus \((E,W,m)\) determines \(r_0,s_0\), and hence
\(\Gamma=\gcd(K_0,T_0)\) and
\(\Gamma^\ast=\Delta_M/\Gamma\).
\end{lemma}

\begin{proof}
The identity \(s_0P_0=K_0+T_0\), divided by \(\Gamma\), gives
\[
 \frac{s_0P_0}{\Gamma}=E^2+W.
\]
For the other formula, substitute \eqref{eq:jparam} into the definition of \(\widehat A\). Recall that \(d_0=G\Gamma\), \(P=GP_0\), and \(S=GS_0\). Expansion yields
\begin{align*}
 4\widehat A
 &=\frac{j^2P_0(3MP_0-2S_0)}{\Gamma^2}-G^2r_0P_0\\
 &=r_0P_0\left(\frac{j^2\Delta_M}{\Gamma^2}-G^2\right)\\
 &=\frac{4F^2r_0P_0}{\Gamma}.
\end{align*}
The second equality uses \eqref{eq:companion-adjugate}; the third uses \eqref{eq:residual-Pell}. Since \(\widehat A=F^2m\), cancellation gives \(m=r_0P_0/\Gamma\).

The two quantities \(m\) and \(E^2+W\) are therefore the coprime integers \(r_0,s_0\) multiplied by the same integer \(P_0/\Gamma\). Their greatest common divisor is exactly this multiplier, giving all formulas in \eqref{eq:slope-reconstruction}.
\end{proof}

\begin{proposition}[Residual rejection of the exceptional odd row]
\label{prop:exceptional-residual-rejection}
The certificate row
\begin{equation}
 (x,y,T,O)=(23,2919,1145,7453)
 \label{eq:exceptional-row-repeat}
\end{equation}
cannot be either packet of an odd ordered collision, in either ordering of
its two defect coordinates.
\end{proposition}

\begin{proof}
The row forces \(M_0=1145\cdot7453=8533685\). Its two companions factor as
\begin{equation}
 3M_0-2=137\cdot186869,\qquad
 3M_0+2=3137\cdot8161,
 \label{eq:M0-companions}
\end{equation}
with four distinct prime factors. There are four cases: either packet can give the row, and its two positive coordinates can occur in either order. We reduce all four cases to the same two equations.

If the row is the first packet, then \((F,E)=(1145,7453)\) and \(\{H,n\}=\{23,2919\}\). Apply the greatest-common-divisor extraction in Proposition~\ref{prop:residual-companion}:
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 (H,n)&G&j&\Gamma\\\hline
 (23,2919)&1&23&586208053=186869\cdot3137\\
 (2919,23)&7&417&1525037909=186869\cdot8161.
\end{array}
\]
For these companion allocations, Theorem~\ref{thm:crossed-slope} gives, respectively,
\begin{align}
 1525037909X^2-429769Y^2&=4\cdot7453^2,
 \label{eq:exceptional-pell-1}\\
 586208053X^2-1118057Y^2&=4\cdot7453^2,
 \label{eq:exceptional-pell-2}
\end{align}
where \((X,Y)=(\lambda,\mu)\), \(X,Y>0\), and \(XY<7453^2\).

If the row is the second packet, then \((E,F)=(1145,7453)\) and \(\{W,m\}=\{23,2919\}\). The slope reconstruction of Lemma~\ref{lem:second-packet-reconstruction} gives
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 (W,m)&k&(r_0,s_0)&\Gamma\\\hline
 (23,2919)&417&(7,3144)&429769\\
 (2919,23)&23&(1,57128)&1118057.
\end{array}
\]
The corresponding complementary divisors \(\Gamma^\ast\) are \(1525037909\) and \(586208053\). Therefore the residual equation \eqref{eq:residual-Pell} is again \eqref{eq:exceptional-pell-1} or \eqref{eq:exceptional-pell-2}, now with \((X,Y)=(j,G)\). Since \(B=E^2H<M_0^2=E^2F^2\), we have \(XY=jG=H<F^2=7453^2\). All four cases have the same stated bounds.

It remains to exclude positive solutions of these two equations. Put \(N=7453\), and write either equation as \(RX^2-SY^2=4N^2\). In both cases \(R>8N^2\). Since \(X\ge1\),
\[
 SY^2=RX^2-4N^2>\frac R2X^2.
\]
Multiply by \(X^2\) and use \(XY<N^2\). This gives the finite bound
\begin{equation}
 RX^4<2SN^4.
 \label{eq:exceptional-quartic-cap}
\end{equation}
For the first equation,
\[
 1525037909\cdot1149^4>2\cdot429769\cdot7453^4,
\]
so \(X\le1148\). Reducing that equation modulo \(S=429769=137\cdot3137\), and inverting \(R\) modulo \(S\), gives
\[
 X^2\equiv275216\pmod{429769}.
\]
Its four roots between zero and \(429768\) are
\[
 85941,\quad104763,\quad325006,\quad343828.
\]
None lies in \(1\le X\le1148\), so this case is impossible.

For the second equation,
\[
 586208053\cdot1853^4>2\cdot1118057\cdot7453^4,
\]
so \(X\le1852\). Reduction modulo \(1118057=137\cdot8161\) gives
\[
 X^2\equiv391856\pmod{1118057}.
\]
Its four roots in the standard residue interval are
\[
 129197,\quad471959,\quad646098,\quad988860.
\]
Again none is small enough. Each root list is complete because each of its two distinct odd prime moduli has exactly two roots, and the Chinese remainder theorem combines their four choices into exactly four residues. The supplementary programs verify the prime factors, all four residues, and the finite bounds independently.
\end{proof}

\subsection[An independent continuant filter and coefficient 300000]
{An independent canonical-continuant filter and coefficient \(300000\)}

Proposition~\ref{prop:exceptional-residual-rejection} already eliminates the
sole odd companion-admissible row below \(100000\).  We retain the following
different necessary test as an independent audit of that rejection and
because the even \(100000\) tier uses it.  We use only a necessary part of
the classical Cohn--Christoffel description
of a Markoff occurrence \cite{Cohn1955,Cohn1971,Reutenauer2026}; the precise
finite continued-fraction form needed here is supplied by
\cite[Theorem~4.1]{CanakciSchiffler2020}.

\begin{lemma}[Canonical continuant necessity]
\label{lem:continuant}
For every occurrence of a Markoff number \(M>2\), there is an integer
\(\rho\) satisfying
\begin{equation}
 \rho^2\equiv-1\pmod M,\qquad \frac{M}{3}<\rho<\frac{M}{2},
 \label{eq:rootwindow}
\end{equation}
such that every partial quotient of the canonical finite regular continued
fraction of \(M/\rho\) (whose last partial quotient is greater than \(1\))
belongs to \(\{1,2\}\).
\end{lemma}

\begin{proof}
The Markoff-tree construction assigns a reduced slope to each ordered occurrence with \(M>2\). Theorem~4.1 of \c{C}anak\c{c}{\i} and Schiffler \cite{CanakciSchiffler2020} gives that occurrence an even palindrome of continued-fraction digits
\[
 [a_r,\ldots,a_1,a_1,\ldots,a_r],
 \qquad a_i\in\{1,2\},\quad a_r=2.
\]
Call the digits \(c_1,\ldots,c_{2r}\). Each matrix associated with a digit is symmetric. Transposing their product reverses the digits, and the palindrome leaves the product unchanged. The continued-fraction matrix is therefore
\begin{equation}
 \prod_{i=1}^{2r}\begin{pmatrix}c_i&1\\1&0\end{pmatrix}
 =\begin{pmatrix}M&\rho\\\rho&\sigma\end{pmatrix}.
 \label{eq:symmetriccontinuant}
\end{equation}
Each factor has determinant \(-1\). The number of factors is even, so \(M\sigma-\rho^2=1\), proving \(\rho^2\equiv-1\pmod M\).

The usual matrix rule for a continued fraction gives
\[
 M/\rho=[c_1;c_2,\ldots,c_{2r}].
\]
Its last digit is \(2>1\), so it is the canonical finite expansion. Its first digit is also two, and the tail \([c_2;\ldots,c_{2r}]\) is strictly greater than one. Hence \(2<M/\rho<3\), or \(M/3<\rho<M/2\). Every digit is one or two, as required.
\end{proof}

For the exceptional row \eqref{eq:exceptionalrow},
\[
 M_0=TO=8533685=5\cdot29\cdot229\cdot257,
\]
and
\[
 3M_0-2=137\cdot186869,\qquad
 3M_0+2=3137\cdot8161.
\]
All four displayed factors are primes congruent to \(1\pmod4\).
The four prime factors of \(M_0\) give sixteen CRT roots of \(-1\).  Exactly
three lie in \((M_0/3,M_0/2)\):
\[
 2863767,\qquad 2981473,\qquad 3368483.
\]
Their continued fractions are
\begin{align*}
 &[2,1,48,1,2,2,1,1,1,1,2,2,1,48,1,2],\\
 &[2,1,6,3,1,6,3,1,1,3,6,1,3,6,1,2],\\
 &[2,1,1,6,1,76,76,1,6,1,1,2].
\end{align*}
Each contains a digit larger than \(2\), so Lemma~\ref{lem:continuant}
rejects the last row.  The exact enumeration has no other companion-admissible
row below \(100000\).  This continuant rejection is independent of the
residual crossed-Pell rejection above.

\begin{theorem}[Final odd exact tier]
\label{thm:300000}
Every hypothetical odd collision satisfies
\begin{equation}
 Hn,Wm\ge100000,\qquad
 F^4,E^4\ge300000M+200000.
 \label{eq:300000tier}
\end{equation}
\end{theorem}

\begin{proof}
Each collision packet satisfies the local block conditions \eqref{eq:blockconditions} and the companion condition of Lemma~\ref{lem:companion}. The hand and local arguments exclude products below \(120\). In the complete enlarged-domain enumeration for \(120\le xy<100000\), only the row \eqref{eq:exceptionalrow} passes the companion test.

Proposition~\ref{prop:exceptional-residual-rejection} excludes that row for either packet and either coordinate order. There is also an independent rejection: Lemma~\ref{lem:continuant} requires a root with only one and two as continued-fraction digits, and the three displayed possible roots all fail this test. Thus no collision packet can have product below \(100000\).

Apply the resulting floor to each defect equation:
\[
 T^4=x^2+y^2+3Mxy\ge(3M+2)xy
 \ge100000(3M+2)=300000M+200000.
\]
These are the claimed inequalities for \(F\) and \(E\).
\end{proof}

\begin{remark}[Nested status]
The \(99\) tier is fully hand proved.  The \(360\), \(201411\), and
\(300000\) tiers are computer-assisted theorems based on an exact finite
reduction.  The \(201411\) tier is not conditional for actual odd Markoff
collisions: Lemma~\ref{lem:companion} makes its added hypothesis automatic.
The final row has two independent exact rejections: the residual crossed-Pell
test and the canonical-continuant test.  Each is a necessary condition for an
actual collision or occurrence in the role where it is used.  The tiers are
retained separately to expose exactly where each gain enters.
\end{remark}

\begin{longtable}{@{}r r r r r l@{}}
\caption{All survivors in the intentionally enlarged domain with
\(120\le xy<100000\).  Eighteen have \(\gcd(x,y)=1\).  The last column records
a domain or companion obstruction; RP/CF denotes the sole row passed to, and
then rejected independently by, the residual crossed-Pell and
continued-fraction filters.}
\label{tab:survivors}\\
\toprule
\(xy\)&\(x\)&\(y\)&\(T\)&\(O\)&obstruction\\
\midrule
\endfirsthead
\toprule
\(xy\)&\(x\)&\(y\)&\(T\)&\(O\)&obstruction\\
\midrule
\endhead
120&5&24&601&603005&\(\ell=7\)\\
624&16&39&1777&2997481&\(\ell=7\)\\
7161&31&231&173&241&\(\ell=19\)\\
8601&1&8601&377&2069&\(\ell=7\)\\
9189&9&1021&101&37&\(\ell=11\)\\
10080&1&10080&269513&647377152493&\(\ell=6359\)\\
10512&9&1168&9409&26413369&\(\ell=7\)\\
26145&9&2905&19093&88738609&\(\ell=191\)\\
41496&56&741&552217&1352701049849&\(\ell=23\)\\
41565&15&2771&197&61&\(\ell=47\)\\
42837&1&42837&141481&22037080561&\(\ell=7\)\\
43557&3&14519&6305&1918121&\(\ell=7\)\\
48960&9&5440&163501&29757646189&\(\ell=7\)\\
49749&23&2163&137&17&\(\ell=11\)\\
67137&23&2919&1145&7453&RP/CF\\
68880&41&1680&2824081&108997629688121&\(\ell=11\)\\
74520&5&14904&1073&5525&\(\ell=7\)\\
75000&125&600&3005&120601&\(\gcd(x,y)=25\); also \(\ell=7\)\\
93093&3&31031&2305&43849&\(\ell=43\)\\
\bottomrule
\end{longtable}

\section{Even normalization and three certified tiers}
\label{sec:even}

The preceding unitary allocation was stated for odd maxima because the prime
\(2\) cannot be inserted into Lemma~\ref{lem:no-split}.  The even case is
nevertheless accessible after a forced normalization by \(4\).  The
congruence used below is classical \cite[Theorem~1]{Zhang2007}; we include the
short derivation needed for the packet construction.

\begin{lemma}[Parity of an even maximum]
\label{lem:even-parity}
Let \(M>2\) be an even Markoff number and write \(M=2M_1\).  Then
\begin{equation}
 M\equiv2\pmod{32},\qquad M_1\equiv1\pmod{16}.
 \label{eq:even-congruence}
\end{equation}
In every occurrence \((a,b,M)\), the entries \(a,b\) are \(1\pmod4\).
\end{lemma}

\begin{proof}
Pairwise coprimality makes \(a,b\) odd. If \(4\mid M\), reducing the Markoff equation modulo four would give \(1+1\equiv0\), which is false. Thus \(M=2M_1\) with \(M_1\) odd.

Every odd prime dividing an entry is \(1\pmod4\), by Lemma~\ref{lem:prime-support}. It follows that \(a,b,M_1\equiv1\pmod4\), including when one of them is one. Write
\[
 a=1+4u,\qquad b=1+4v,\qquad M_1=1+4w.
\]
Substitute these expressions in \(a^2+b^2+4M_1^2=6M_1ab\) and reduce modulo \(32\). The result is
\[
 16\bigl((u^2-u)+(v^2-v)\bigr)-24w\equiv0\pmod{32}.
\]
Both \(u(u-1)\) and \(v(v-1)\) are even, so the first term vanishes modulo \(32\). Hence \(32\mid24w\), or \(4\mid w\). Therefore \(M_1=1+4w\equiv1\pmod{16}\), and doubling gives \(M\equiv2\pmod{32}\).
\end{proof}

For an even ordered collision, put
\begin{equation}
 A_0=\frac A4,\quad B_0=\frac B4,\quad C_0=\frac C4,\quad
 \widehat A_0=\frac{\widehat A}{4},\quad
 \widehat B_0=\frac{\widehat B}{4}.
 \label{eq:even-normalized-variables}
\end{equation}
These are integers.  Indeed, all four smaller entries are \(1\pmod4\), so
the definitions of \(A,B,C\) give \(4\mid A,B,C\); and, since
\(M\equiv2\pmod4\),
\[
 \widehat A=3Maa'-a'b-ab'\equiv2-1-1\equiv0\pmod4,
\]
with the same calculation for \(\widehat B\).  Dividing the determinant
identity and the complementary conics by \(16\) gives
\begin{align}
 A_0B_0&=M_1^2C_0,
 \label{eq:even-ABC}\\
 A_0^2+\widehat A_0^2+3MA_0\widehat A_0&=M_1^4,
 \label{eq:even-Aconic}\\
 B_0^2+\widehat B_0^2+3MB_0\widehat B_0&=M_1^4.
 \label{eq:even-Bconic}
\end{align}

\begin{theorem}[Normalized even collision allocation]
\label{thm:even-allocation}
If an even Markoff number \(M>2\) admits an ordered collision, then there
are coprime proper unitary factors \(F,E>1\) of \(M_1=M/2\) and positive
integers \(H,W,n,m\) such that
\begin{equation}
 M_1=FE,\qquad
 A=4F^2W,\quad B=4E^2H,\quad C=4HW,
 \label{eq:even-unitary-packet}
\end{equation}
and
\begin{equation}
 \widehat A=4F^2m,\qquad \widehat B=4E^2n.
 \label{eq:even-hat-packet}
\end{equation}
Moreover,
\begin{align}
 n^2+3MHn+H^2&=F^4,
 \label{eq:even-defectF}\\
 m^2+3MWm+W^2&=E^4,
 \label{eq:even-defectE}
\end{align}
and
\begin{equation}
 \gcd(F,H)=\gcd(H,n)=1,\qquad
 \gcd(E,W)=\gcd(W,m)=1.
 \label{eq:even-defect-gcds}
\end{equation}
\end{theorem}

\begin{proof}
We allocate each complete prime-power factor of \(M_1\) to one side of the normalized identity. Let \(p^e\unitary M_1\). The prime \(p\) is odd. Lemma~\ref{lem:no-split} says it cannot divide both \(A_0\) and \(B_0\). Comparing prime exponents in \eqref{eq:even-ABC} gives
\[
 \ord_p(A_0)+\ord_p(B_0)=2e+\ord_p(C_0).
\]
One exponent on the left is zero, so the other is at least \(2e\). Allocate \(p^e\) to \(F\) if its square divides \(A_0\), and to \(E\) if its square divides \(B_0\). This gives
\[
 M_1=FE,\quad\gcd(F,E)=1,\quad
 A_0=F^2W,\quad B_0=E^2H,
\]
and the normalized identity then gives \(C_0=HW\).

The factors are proper. If \(F=1\), then \(M_1^2=E^2\mid B_0\), whereas \(0<B_0<M^2/4=M_1^2\). This is impossible. If \(E=1\), the same argument applies to \(A_0\). Multiplying the normalized quantities by four proves \eqref{eq:even-unitary-packet}.

For a prime block \(p^e\unitary F\), suppose \(v=\ord_p(\widehat A_0)<2e\). In \eqref{eq:even-Aconic}, the term \(\widehat A_0^2\) has exponent \(2v\). The exponents of \(A_0^2\) and \(M_1^4\) are at least \(4e\), and that of \(3MA_0\widehat A_0\) is at least \(3e+v\). All exceed \(2v\). Division by \(p^{2v}\) would leave one nonzero term modulo \(p\), a contradiction. Hence \(F^2\mid\widehat A_0\). The other conic gives \(E^2\mid\widehat B_0\). Write \(\widehat A_0=F^2m\), \(\widehat B_0=E^2n\).

Substitution in the normalized conics, followed by division by \(F^4\) and \(E^4\), gives the two defect equations. If a prime divided \(F,H\), or \(E,W\), it would divide both \(A,B\), which is excluded. Finally, a prime dividing both coordinates \(H,n\) of the first defect equation would divide \(F\), contradicting \(\gcd(F,H)=1\). The other equation proves \(\gcd(W,m)=1\) in the same way.
\end{proof}

Combining Zhang's \(2\)-adic congruence with Srinivasan's determinant
splitting thus gives the normalized packet above.  The underlying coprime
factorization and the twice-prime-power consequence are not asserted as new
\cite{Srinivasan2009}.  To the best of our knowledge, the coefficient-
\(6TO\) packet and the explicit floors below have not previously been
recorded.

Abstract either defect equation as
\begin{equation}
 x^2+y^2+6TOxy=T^4,\qquad TO=M_1\equiv1\pmod{16},
 \label{eq:even-generic-defect}
\end{equation}
where \(T,O>1\) are coprime, neither is divisible by \(3\), every prime
dividing \(TO\) is \(1\pmod4\), and \(\gcd(x,y)=1\).

\begin{lemma}[The sharp local floor \(72\)]
\label{lem:even72}
Every solution of \eqref{eq:even-generic-defect} satisfying these block
conditions has \(xy\ge72\).  The value \(72\) is sharp for this local
relaxation.
\end{lemma}

\begin{proof}
Reduction modulo three shows that exactly one of \(x,y\) is divisible by three. Since \(T^4\equiv1\pmod{16}\) and \(TO\equiv1\pmod{16}\), reduction modulo \(16\) gives
\begin{equation}
 x^2+6xy+y^2\equiv1\pmod{16}.
 \label{eq:even-residue-packet}
\end{equation}
Take \(x\le y\). Under \(xy<72\), the coprime pairs satisfying these two congruence conditions are exactly
\[
\begin{gathered}
 (1,18),(1,24),(1,42),(1,48),(1,66),\\
 (2,3),(2,9),(2,27),(2,33),\\
 (3,4),(3,10),(3,20),(5,6),(5,12),(6,7).
\end{gathered}
\]
For each pair, the equation forces \(T\mid x^2+y^2\) and
\begin{equation}
 O=\frac{T^3-(x^2+y^2)/T}{6xy}.
 \label{eq:even-solveO}
\end{equation}
List the divisors \(T>1\) having only prime divisors \(1\pmod4\), and substitute each in this formula. The only integer values \(O>1\) are the following; every one fails a block condition.
\[
\begin{array}{@{}r r r r l@{}}
\toprule x&y&T&O&\text{obstruction}\\\midrule
1&18&325&317853&3\mid O\\
1&24&577&1334028&2\mid O\\
1&42&1765&21818937&3\mid O\\
1&48&2305&42522648&2\mid O\\
1&66&4357&208865877&3\mid O\\
2&3&13&61&TO\equiv9\pmod{16}\\
3&4&25&217&7\mid O\\
5&6&61&1261&TO\equiv9\pmod{16}\\
6&7&85&2437&TO\equiv9\pmod{16}\\\bottomrule
\end{array}
\]
Thus \(xy<72\) is impossible. To check sharpness for the stated local conditions, take
\[
 (x,y,T,O)=(8,9,145,7057),\qquad145=5\cdot29.
\]
The number \(7057\) is prime and \(1\pmod4\); the two blocks are coprime and have product \(1\pmod{16}\). Moreover,
\[
 8^2+9^2=145,\qquad1+432\cdot7057=145^3.
\]
Multiplying the second identity by \(145\) verifies the defect equation. This admissible local row has product \(72\), proving sharpness for the relaxation.
\end{proof}

The separate even certificate enumerates the intentionally enlarged domain
\(72\le xy<100000\) twice, first by pairs and then by products.  It retains
\(65\) local rows, of which \(63\) satisfy \(\gcd(x,y)=1\).  Applying
Lemma~\ref{lem:companion} to the actual candidate maximum \(M=2TO\) leaves
exactly four primitive rows:
\begin{equation}
\begin{array}{@{}r r r r r r@{}}
\toprule
xy&x&y&T&O&M=2TO\\
\midrule
1014&3&338&61&37&4514\\
7140&84&85&14281&67987081&1941847007522\\
74256&272&273&148513&7352086561&2183760862867586\\
96624&9&10736&613&397&486722\\
\bottomrule
\end{array}
\label{eq:even-companion-rows}
\end{equation}
Since \(M=2M_1\), one has
\(3M\mathbin{\pm}2=2(3M_1\mathbin{\pm}1)\); hence the odd-prime companion
test is equivalently applied to \(3M_1\mathbin{\pm}1\).  The first row proves
sharpness for that relaxation: with \(M_1=2257\),
\[
 3M_1-1=2\cdot5\cdot677,\qquad
 3M_1+1=2^2\cdot1693,
\]
so all odd companion primes are \(1\pmod4\).

The canonical test of Lemma~\ref{lem:continuant} uses the even maximum
\(M=2TO\), not the half-maximum.  For \(M=4514\), the interval roots are
\(1597,1819\), with continued fractions
\[
 [2,1,4,1,3,3,1,4,1,2],\qquad [2,2,13,13,2,2].
\]
The middle two rows in \eqref{eq:even-companion-rows} have no root of
\(-1\) in \((M/3,M/2)\).  For \(M=486722\), the interval roots are
\(191291,193673\), with continued fractions
\[
 [2,1,1,5,7,1,2,2,1,7,5,1,1,2],
 \quad
 [2,1,1,18,1,1,3,3,1,1,18,1,1,2].
\]
Every displayed expansion has a digit greater than \(2\).  Thus all four
rows fail the canonical-continuant necessity.

\begin{theorem}[Certified even tiers]
\label{thm:even-tiers}
Every hypothetical even collision satisfies the hand tier
\begin{equation}
 Hn,Wm\ge72,\qquad F^4,E^4\ge216M+144.
 \label{eq:even216}
\end{equation}
The exact companion-prime certificate strengthens this to
\begin{equation}
 Hn,Wm\ge1014,\qquad F^4,E^4\ge3042M+2028,
 \label{eq:even3042}
\end{equation}
and the canonical-continuant certificate gives
\begin{equation}
 Hn,Wm\ge100000,\qquad F^4,E^4\ge300000M+200000.
 \label{eq:even300000}
\end{equation}
The floors \(72\) and \(1014\) are sharp for their stated relaxations;
\(100000\) is a certified cutoff, not a sharpness claim.
\end{theorem}

\begin{proof}
Each packet in Theorem~\ref{thm:even-allocation} has \((T,O)=(F,E)\) or \((E,F)\), with actual maximum \(M=2TO\). Lemma~\ref{lem:even72} gives the hand floor \(xy\ge72\). In the complete search above this floor and below \(100000\), the companion filter leaves exactly the four displayed rows, whose smallest product is \(1014\). Thus the necessary companion condition improves the floor to \(1014\).

The continued-fraction condition must be applied modulo the full maximum \(M\). Two of those four rows have no root in its required interval, and the other two have only the displayed continued fractions, each containing a digit above two. Thus none is a Markoff occurrence, and the final floor is \(100000\).

For each established floor \(B_0\), either packet satisfies
\[
 T^4=x^2+y^2+3Mxy\ge(3M+2)xy\ge B_0(3M+2).
\]
Substituting \(B_0=72,1014,100000\) gives the three claimed quartic bounds. The rows at products \(72\) and \(1014\) prove sharpness only for their specified relaxations; no row establishes sharpness at \(100000\).
\end{proof}

\begin{remark}[Provenance of the even tiers]
The \(72\) tier is proved entirely in the article.  The \(1014\) and
\(100000\) tiers are computer-assisted theorems certified by two separately
implemented exact-integer traversals supplied in the supplementary archive.
The companion and canonical filters are necessary for every actual Markoff
occurrence by Lemmas~\ref{lem:companion} and \ref{lem:continuant}.
\end{remark}

\section{Intrinsic unitary-gap and tail consequences}
\label{sec:consequences}

For the odd case, it is useful to state all four tiers at once.  Let \(B_0\) be one of
\[
 33,\quad120,\quad67137,\quad100000,
\]
and put \(\mathcal C=3B_0\).  The corresponding tier says
\begin{equation}
 F^4,E^4\ge \mathcal C M+\frac{2\mathcal C}{3}.
 \label{eq:Ctier}
\end{equation}

\begin{theorem}[Intrinsic unitary-gap criterion]
\label{thm:unitarygap}
Let \(M\) be an odd Markoff number.  At any certified coefficient
\(\mathcal C\in\{99,360,201411,300000\}\),
\begin{equation}
 u_*(M)^4<\mathcal C M+\frac{2\mathcal C}{3}
 \quad\Longrightarrow\quad M\text{ is unique}.
 \label{eq:generalunitarygap}
\end{equation}
\end{theorem}

\begin{proof}
The maximum \(M=1\) has the single ordered occurrence \((1,1,1)\). For \(M>1\), suppose a collision existed and set \(d=\min(F,E)\) in Theorem~\ref{thm:allocation}. This is a unitary divisor of \(M\) and satisfies \(d\le\sqrt M\), so it belongs to the set defining \(u_*(M)\). Hence \(d\le u_*(M)\).

The chosen collision tier gives \(d^4\ge\mathcal C M+2\mathcal C/3\). Together with the assumed inequality, this would give
\[
 \mathcal C M+2\mathcal C/3\le d^4\le u_*(M)^4
 <\mathcal C M+2\mathcal C/3,
\]
a contradiction. Thus no collision exists.
\end{proof}

\begin{theorem}[Even intrinsic unitary-gap criterion]
\label{thm:even-unitarygap}
Let \(M>2\) be an even Markoff number and put \(M_1=M/2\).  At any
certified even coefficient
\[
 \mathcal C\in\{216,3042,300000\},
\]
with respectively hand, companion-certificate, and continuant-certificate
provenance,
\begin{equation}
 u_*(M_1)^4<\mathcal C M+\frac{2\mathcal C}{3}
 \quad\Longrightarrow\quad M\text{ is unique}.
 \label{eq:even-generalunitarygap}
\end{equation}
\end{theorem}

\begin{proof}
Suppose a collision existed. Theorem~\ref{thm:even-allocation} gives a unitary split \(M_1=FE\). Its smaller factor \(d=\min(F,E)\) is a unitary divisor at most \(\sqrt{M_1}\), so \(d\le u_*(M_1)\).

The chosen tier in Theorem~\ref{thm:even-tiers} bounds each factor's fourth power below by \(\mathcal C M+2\mathcal C/3\). Therefore
\[
 \mathcal C M+2\mathcal C/3\le d^4\le u_*(M_1)^4
 <\mathcal C M+2\mathcal C/3,
\]
which is impossible. Notice that the divisor function uses \(M_1\), while the quartic bound uses the full maximum \(M\).
\end{proof}

For a composite tail, define
\begin{equation}
 \mathcal G(N)=\frac{N}{u_*(N)^4}
 =\min_{\substack{UV=N\\\gcd(U,V)=1}}
   \frac{\max(U,V)}{\min(U,V)^3}.
 \label{eq:Gfunctional}
\end{equation}
The equality follows by putting \(d=\min(U,V)\): the displayed ratio is
\(N/d^4\), minimized by the largest unitary \(d\le\sqrt N\).

\begin{theorem}[Composite unitary tail]
\label{thm:compositetail}
Let \(M=kN\) be an odd Markoff number with \(\gcd(k,N)=1\).  At any
certified coefficient \(\mathcal C\), the condition
\begin{equation}
 k^3u_*(N)^4\le\mathcal C N,
 \quad\text{equivalently}\quad
 k^3\le\mathcal C\mathcal G(N),
 \label{eq:compositetail}
\end{equation}
guarantees that \(M\) is unique.
\end{theorem}

\begin{proof}
Assume there is a collision, with unitary split \(M=FE\). Because \(\gcd(k,N)=1\), every prime-power block of \(N\) lies wholly in one of these two factors. Write its resulting split as \(N=XY\), with \(\gcd(X,Y)=1\), and choose the names so that \(X\le Y\). Then \(X\le u_*(N)\).

The collision factor containing \(X\) has the form \(dX\), where \(d\) is a unitary divisor of \(k\). It is therefore at most \(k u_*(N)\). Apply the collision tier to this factor and the assumed bound to its upper estimate:
\[
 \mathcal C kN+\frac{2\mathcal C}{3}
 \le(dX)^4\le k^4u_*(N)^4\le\mathcal C kN.
\]
The positive term \(2\mathcal C/3\) makes this chain impossible. It also explains why a non-strict inequality is allowed in the hypothesis.
\end{proof}

Taking \(N=q^e\) makes \(u_*(N)=1\), proving
Corollary~\ref{cor:tail-intro}.  More generally, if \(N=XY\) has exactly two
coprime primary blocks with \(X<Y\), then \eqref{eq:compositetail} is
\((kX)^3\le\mathcal C Y\).

The even analogue applies to the odd core of the maximum.

\begin{theorem}[Even composite unitary tail]
\label{thm:even-compositetail}
Let \(M=2kN\) be an even Markoff number with \(\gcd(k,N)=1\).  At any
certified even coefficient \(\mathcal C\in\{216,3042,300000\}\), the
condition
\begin{equation}
 k^3u_*(N)^4\le2\mathcal C N
 \label{eq:even-compositetail}
\end{equation}
guarantees that \(M\) is unique.
\end{theorem}

\begin{proof}
Suppose there is a collision. Its unitary factorization is now of \(M/2=kN\). Split the complete prime-power blocks of \(N\) according to the two collision factors, writing \(N=XY\) with \(X\le Y\). As before, \(X\le u_*(N)\), and the collision factor containing \(X\) is \(dX\) for a unitary divisor \(d\) of \(k\). Thus \(dX\le k u_*(N)\).

The even tier uses \(M=2kN\). It and the assumed bound give
\[
 2\mathcal C kN+\frac{2\mathcal C}{3}
 \le(dX)^4\le k^4u_*(N)^4\le2\mathcal C kN,
\]
a contradiction. Hence the maximum is unique.
\end{proof}

\begin{example}[The tier transition at \(51641\)]
\label{ex:51641}
The Markoff triple \((13,1325,51641)\) shows directly that
\[
 51641=113\cdot457
\]
is a Markoff number.  It has \(u_*(51641)=113\) and
\(113^4=163047361\).  The right sides of
\eqref{eq:generalunitarygap} are
\[
 5112525,\quad18591000,\quad10401199725,\quad15492500000
\]
for the four coefficients in order.  Thus this intrinsic test does not close
the number at tiers \(99\) or \(360\), but it does at tier \(201411\), before
either final-row rejection is used.  The example illustrates the logical
role of the intermediate tier and proves that the present sufficient unitary-gap
criterion is strictly stronger than Button's coefficient-\(1\) criterion.  It
is not a claim that the uniqueness of \(51641\) was previously unknown by all
other methods.
\end{example}

\section{Certificate protocol and reproducibility}
\label{sec:reproducibility}

\paragraph{Use of generative AI in the research methodology.}
OpenAI ChatGPT and Codex were used for mathematical exploration, provisional proof drafting and review, exact-arithmetic code development and testing, reference checking, and manuscript preparation. This assistance included substantive research and writing, beyond copy editing. AI outputs were treated as proposals requiring mathematical justification; the proofs and the supplied executable checks provide the stated evidence. The author directed the research and is responsible for the final text, arguments, references, and code.
The supplied checks are exact computational certificates, not a formal proof-assistant verification or an external referee report.

The supplementary archive contains six current proof programs.  Four certify
the odd and normalized-even defect-product enumerations: the two primary
programs enumerate pairs first, emit deterministic JSON/CSV/text objects, and
include internal product-order cross-checks; the two standalone programs
enumerate products first, import no primary code, and independently implement
factorization, divisors, admissibility, companion filtering, CRT, and continued
fractions.  Two further, independently structured programs certify the odd
residual crossed-Pell rejection.  Specifically, the files are
\begin{enumerate}[label=\arabic*.]
\item \path{verify_four_tiers.py} and
\path{verify_four_tiers_product_first.py} for the four odd tiers;
\item \path{verify_odd_crossed_pell.py} and
\path{verify_odd_crossed_pell_divisor_first.py} for the residual allocation,
the four packet/coordinate orientations, the complete modular root lists, and
the product-chamber bounds used in the final odd rejection;
\item \path{verify_even_tiers.py} and
\path{verify_even_tiers_product_first.py} for the three normalized even tiers;
\item deterministic machine-readable results, exact tables, and reference
transcripts in the following four directories.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\path{generated/} & \path{generated_even/}\\
\path{generated_crossed_pell/} &
\path{generated_crossed_pell_divisor_first/}
\end{tabular}
\end{center}
\item \path{MANIFEST.sha256}, hashing every archived source and result; and
\item \path{legacy/verify_defect_120.py} and
\path{legacy/verify_defect_global_100000.py}, retained as provenance for the
original odd-tier programs from which the unified odd certificate was
reconstructed.
\end{enumerate}

The principal commands are
\begin{lstlisting}
python3 verify_four_tiers.py --mode primary --output-dir odd_replay
python3 verify_four_tiers_product_first.py
python3 verify_four_tiers.py --mode both
python3 verify_odd_crossed_pell.py --output-dir crossed_pell_replay
python3 verify_odd_crossed_pell_divisor_first.py \
  --output-dir crossed_pell_divisor_replay
python3 verify_even_tiers.py --mode primary --output-dir even_replay
python3 verify_even_tiers_product_first.py
python3 verify_even_tiers.py --mode both
\end{lstlisting}
All six current verifiers are also replayed under \texttt{python3 -O}, so no
mathematical check depends on optimization-sensitive assertions.  Python 3.10
or later is required; the six proof programs use only the standard library. The separate plotting program \path{draw_fg.py} uses NumPy and Matplotlib.  No floating-point
value enters a certificate test. The new figure is a numerical illustration of the stated functions and is not used in the proof.  Environment and timing metadata appear
only in the run logs and are not part of the deterministic certificate files.

The odd primary program records the exhaustive counts in
Table~\ref{tab:counts}.  The modulo-\(3\) gate is the proved condition that
exactly one of \(x,y\) is divisible by \(3\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l r r@{}}
\toprule
count & \(33\le xy<120\) & \(120\le xy<100000\)\\
\midrule
pairs before modulo-\(3\) gate & 236 & 583217\\
pairs after modulo-\(3\) gate & 91 & 246960\\
divisors of \(x^2+y^2\) examined & 530 & 2942721\\
admissible target divisors \(T\) & 209 & 1307435\\
survivors in enlarged domain & 0 & 19\\
of which \(\gcd(x,y)=1\) & 0 & 18\\
\bottomrule
\end{tabular}
\caption{Exact enumeration counts emitted by the primary verifier.}
\label{tab:counts}
\end{table}

Table~\ref{tab:even-counts} records the corresponding pair-first counts for
the even coefficient-\(6TO\) traversal over \(72\le xy<100000\).
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l r@{}}
\toprule
count & value \\
\midrule
pairs before modulo-\(3\) gate & 583354\\
pairs after modulo-\(3\) gate & 247013\\
divisors of \(x^2+y^2\) examined & 2943053\\
admissible target divisors \(T\) & 1307570\\
survivors in enlarged domain & 65\\
of which \(\gcd(x,y)=1\) & 63\\
companion-prime survivors & 4\\
canonical-continuant survivors & 0\\
\bottomrule
\end{tabular}
\caption{Exact counts emitted by the primary even verifier.}
\label{tab:even-counts}
\end{table}

The source hashes at the time of submission preparation are
\begin{center}
\scriptsize\ttfamily
\begin{tabular}{@{}l l@{}}
\toprule
file & SHA-256\\
\midrule
verify\_four\_tiers.py
 & 46b0d81367e8a94684a32f6dc08fce484ccd8ab005d4c0946d61b3b1b9a79cc5\\
verify\_four\_tiers\_product\_first.py
 & b908dfd28df6c540088f0caf5c83f5ea85d23752f638f95d938c9bb2f3cc8231\\
verify\_odd\_crossed\_pell.py
 & 6388d0e8a50c65a3f5e741ede96e2314931c991324185fd3ca3d5f6178ce18aa\\
verify\_odd\_crossed\_pell\_divisor\_first.py
 & d7143b2be8471c77a1721775b41743fcd4e0be3b7303a96c584e9b7a3519ab72\\
verify\_even\_tiers.py
 & 01f8bb050d3e16bcd9b424ec1d9fb6123c4f60f8feb446ff521df9e130df140c\\
verify\_even\_tiers\_product\_first.py
 & 10c111181f945c49c0a4d3e72766f88a712c467ea7476d43a260c7cfef279ed9\\
legacy/verify\_defect\_120.py
 & 8cd0ab00f3546e2340a2380b780fbb0415331fadc93264d99ed7078863a93a27\\
legacy/verify\_defect\_global\_100000.py
 & 805e94175bf906f6ba70b0e0da0ae6486d72476c6fc24a8dee42f825baff3874\\
\bottomrule
\end{tabular}
\end{center}
The archive manifest is authoritative if any filename is moved or any source
is revised.

To reproduce the mathematical certificate, a reader can use the following checks.
\begin{enumerate}[label=(\roman*)]
\item verify the manifest before executing code;
\item run all six current verifiers under a standard interpreter and under
\texttt{python3 -O};
\item compare the nineteen-row enlarged-domain CSV against
Table~\ref{tab:survivors} and verify that eighteen rows have
\(\gcd(x,y)=1\);
\item compare the sixty-five-row even tables, verify that sixty-three rows are
primitive, and verify the standalone program's canonical four-column
row-serialization digest against the reference transcript;
\item independently multiply each row into its odd or even defect equation;
\item verify every displayed companion witness and factorization in both
parity sectors;
\item recompute the odd and even CRT roots, canonical-interval roots, and
continued fractions;
\item compare the two residual-orientation tables, verify all four
packet/coordinate cases, and recompute the two crossed equations, their
product-chamber caps, and their complete modular square-root lists.
\end{enumerate}

\section{Scope and remaining problem}
\label{sec:scope}

The argument gives a rigorous partial theorem, not a proof of full unicity.
It establishes that a hypothetical odd collision must admit a proper unitary
factorization of \(M\) whose two factors satisfy strong quartic lower bounds.
For an even collision the corresponding proper unitary factorization is of
the odd core \(M/2\), with the same final quartic bound.  In either parity the
prime-power blocks therefore cannot be allocated too unevenly in this
quantified sense.  No fixed coefficient alone can exclude every increasingly
balanced unitary allocation.

The determinant argument does give a precise blockwise switch for elementary
occurrence roots.  For a collision, set
\[
 t\equiv ba^{-1},\qquad t'\equiv b'(a')^{-1}\pmod M.
\]
Both satisfy \(u^2\equiv-1\pmod M\).  If \(p^e\unitary F\), then
\(F^2\mid A\) gives \(tt'\equiv1\pmod{p^e}\), and hence
\(t'\equiv-t\pmod{p^e}\).  If \(p^e\unitary E\), then \(E^2\mid B\)
gives \(t'\equiv t\pmod{p^e}\).  Thus a collision switches exactly the
\(F\)-blocks for these ratio roots.  The present paper does not identify this
ratio root with the canonical interval root of Lemma~\ref{lem:continuant} in a
form uniform enough to finish the conjecture.

The crossed-Pell reconstruction in Section~\ref{sec:residual-companion}
recovers additional primitive-slope information and couples the two defect
packets.  For the final-row certificate, this coupling is more restrictive
than the companion unitary and quadratic-residue conditions alone.  It does
not, however, uniformly identify an elementary occurrence root with the
canonical interval root, nor does it preclude every balanced unitary
allocation.

The determinant and continuant viewpoints therefore suggest a narrow next
problem.

\begin{problem}[Unitary switch separation]
\label{prob:switch}
For an odd ordered collision, let \(K=M\); for an even ordered collision, let
\(K=M/2\).  In either case write the collision split as \(K=FE\).  Relate the
two ratio roots above to the canonical roots \(\rho,\rho'\) supplied by
Lemma~\ref{lem:continuant}.  In the even case, \(K\) is only the split modulus:
the canonical roots remain roots of \(-1\) modulo the full maximum \(M\).
Prove that no two canonical roots attached to distinct occurrences can satisfy
\[
 \rho'\equiv-\rho\pmod F,\qquad
 \rho'\equiv \rho\pmod E
\]
while both lie in the canonical interval and have only \(\{1,2\}\)-digits.
\end{problem}

The certified tiers treat both parity sectors and eliminate every collision
whose relevant unitary allocation is sufficiently unbalanced.
Problem~\ref{prob:switch} asks for both the missing canonical-root bridge and
the universal separation needed in the balanced range.

\section*{Statements and Declarations}
\paragraph{Data and code availability.}
Online Resource 1 (\texttt{ESM\_1.zip}) supplies the six current proof programs, machine-readable certificate results, enlarged-domain row tables, reference transcripts, and SHA-256 manifest supporting this article. The programs require Python 3.10 or later and use only its standard library. No external empirical dataset is used.
\paragraph{Supplementary information.}
Online Resource 1: Exact finite certificates for the odd and normalized-even collision tiers, including two independent implementations of the residual crossed-Pell rejection, the program and parameters for Figure~\ref{fig:fglog}, and instructions for reproduction.
\paragraph{Generative AI assistance.}
The substantive uses of OpenAI ChatGPT and Codex in mathematical exploration, proof drafting, code development, testing, and writing are described in Section~\ref{sec:reproducibility}. The author is responsible for the article and its accompanying code and results.
\paragraph{Author contribution.}
Elleard Felix Webster Heffern formulated the research questions and framework, directed the investigation, and is responsible for the article and its accompanying materials.
\paragraph{Funding.}
This research received no funding.
\paragraph{Competing interests.}
The author declares no competing interests.
\paragraph{Related work by the author.}
The separate manuscript \emph{Chebyshev Reference Bounds and Certified Spectral Refinement for Markov Numbers} develops bounds for matrix products and localization of possible collisions among Farey labels. The present article proves arithmetic constraints on a shared maximum and uses separate finite certificates. Neither manuscript requires the other's results. Earlier versions of the present arithmetic work circulated under the titles \emph{Quantitative Unitary-Factor Bounds for Collisions of Markov Triples} and \emph{Unitary-Factor Obstructions to Collisions of Markov Triples}; these are related versions of this work, not independent companion contributions.

\end{document}